\documentclass[11pt]{article}
\usepackage[margin=1.03in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{174D70}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Refined local lifting of dihedral 2-groups in characteristic two},
 pdfsubject={Research note. Proposed proof for review.}}
\usepackage{enumitem}
\setlist{nosep,leftmargin=*}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\dd}{\mathrm d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\CC}{\mathcal C}
\newcommand{\V}{\mathsf V}
\newcommand{\F}{\mathsf F}
\newcommand{\m}{\mathfrak m}
\newcommand{\wt}{\widetilde}
\newcommand{\ol}{\overline}
\newcommand{\vp}{\varpi}
\newcommand{\nr}{\mathrm N}
\newcommand{\cor}{\operatorname{cor}}
\newcommand{\cl}{\operatorname{cl}}
\title{Refined local lifting for dihedral $2$-groups}
\author{Research draft \textperiodcentered\ proposed proof for review%
\thanks{Andrew Obus asked the question addressed in this paper.
Huy Dang provided the prompts, and ChatGPT wrote the paper.}}
\date{17 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We consider a prescribed smooth marked lift of a quotient of a local
dihedral cover in characteristic two. We propose an induction which
keeps this lift throughout. For a cluster containing $m$ old rotation
pairs and $2j$ fixed points of the involution, the minimal step requires
$m+j-1$ new pairs. The sum of the rotation depth and the valuation of the
normalized displacement of the involution has slope $m+j-1$
in the quotient coordinate. We compute
the equation for the new differential by corestriction. If the rotation
depth becomes zero first, a norm equation on a closed disc replaces
the differential construction. Its special fibre can be studied by
factoring polynomials on an Artin--Schreier line.
\end{abstract}

\section{The marked problem}\label{intro}
Let $k$ be algebraically closed of characteristic two. Write
\[
 G=D_{2^n}=\langle\rho,\tau\mid\rho^{2^n}=\tau^2=1,\
              \tau\rho\tau=\rho^{-1}\rangle,\qquad n\ge1.
\]
Thus the subscript is the rotation order and $|G|=2^{n+1}$.
In particular $D_2=C_2^2$ and $D_4$ has order eight.

\begin{thm}[Proposed refined statement]\label{main}
Let $Y\to X$ be a local $G$-cover of smooth formal discs over $k$,
let $I\triangleleft G$, and write $Z=Y/I$. Fix a smooth $G/I$-lift
$\mathcal Z\to\mathcal X$ of $Z\to X$ over a complete discrete
valuation ring $R$ of characteristic zero with residue field $k$,
including a $G/I$-equivariant identification on the special fibre.
After a finite extension of $R$ there exists a smooth marked
$G$-lift $\mathcal Y\to\mathcal X$ and an isomorphism
\[
                     \mathcal Y/I\simeq\mathcal Z
\]
over $\mathcal X$, equivariant for $G/I$ and inducing the given
identification on reduction. All data are base changed to the same ring.
\end{thm}

This is the formulation of the refined problem in \cite{DO}.
The complement here has order equal to the residue characteristic.
Neither the tame averaging operator nor a choice of a convenient
lift of the involution is available. The ordinary problem in order
eight was proved by Weaver \cite{Weaver}. See also \cite{Obus} for
the background to the ordinary and weak problems. This draft makes a
stronger proposal and should be read as an argument to be checked.
In particular the construction in Sections~\ref{vertical}--\ref{zero}
is new to this version. The ordinary lifting note is independent of it.

There are two steps. If $I$ contains a reflection, normality gives
$\rho^2\in I$, so the quotient is trivial or quadratic. Otherwise
$I$ is a subgroup of the rotations.
Every proper quotient of this kind with at least four elements
is an earlier member of
\[
       D_2\ \longleftarrow\ D_4\ \longleftarrow\ \cdots\
                       \longleftarrow\ D_{2^n}.
\]
Each arrow kills the central involution. We first extend a given
quadratic lift to the marked biquadratic quotient. For every subsequent
arrow, the lower cover, its projection to the quadratic disc and the
involution of that disc are fixed.

\begin{prop}[One step]\label{step}
Let the prescribed lower lift have group $D_{2^l}$, $l\ge1$.
Let $b$ be the jump of the quadratic quotient by rotations and $U$
the last jump of the lower rotation character over the quadratic
field. If the next rotation jump is $2U+b+2a$, the proposed construction
adds exactly
\[
                      \frac{U+b}{2}+a
\]
free pairs of rotation branch points. Here $a=0$ or $a$ is a positive
odd integer. It retains the full marked lower lift.
\end{prop}

The count in the proposition is forced by the different. The main
problem is that the old pairs and the fixed points may separate in
any order. Section~\ref{paths} describes the resulting induction.
Sections~\ref{vertical}--\ref{zero} construct its initial characters.
Sections~\ref{move} and~\ref{large} give the coefficient argument that
recovers the prescribed cover. We include the calculation of the jumps
from the ordinary note for clarity. Appendix~\ref{direct} gives a
separate direct argument in orders eight and sixteen for the
small lower jumps specified in Proposition~\ref{smalldirect}.

\section{The cyclic jumps over the quadratic field}\label{sec:char}
Put $K=k((x))$, let $E=K(y)$ be the fixed field of the rotations,
and write $y^2+y=A$ with $A$ reduced of pole order $b$. Reduced means
a polynomial in $x^{-1}$ with only positive odd exponents. Write
$\sigma y=y+1$. In length $l$ Witt vectors put
\[
 T=[y]-[y+1],\qquad
 C_l(H)=[H]\F T=[Hy^2]-[H(y+1)^2]\qquad (H\in K).
\]
Here brackets denote Teichm\"uller vectors. We use the Witt
Frobenius $\F$ and Verschiebung $\V$. All differences of Witt
vectors use Witt addition.

\begin{lem}\label{form}
After choosing the generators, the rotation character is given by
the Artin--Schreier--Witt equation
\begin{equation}\label{witt}
  (\F-1)\mathbf z=\sum_{i=1}^n\V^{i-1} C_{n-i+1}(H_i),
  \qquad H_1=B ,
\end{equation}
with all $H_i$ reduced. We may assume $f=\deg_{x^{-1}} B>0$ and
$\deg_{x^{-1}}(A+B)=\max(b,f)$. In particular, if $b=f$, the
leading coefficients of $A$ and $B$ differ.
\end{lem}
\begin{proof}
The right hand side changes sign under $\sigma$, so the reflection
can act by $\mathbf z\mapsto-\mathbf z$. Translations by
$W_n(\FF_2)$ give the rotations. At length one $C_1(B)=B$.
In the biquadratic quotient choose the lesser of the two other
conductors for $f$, interchanging $B$ and $B+A$ if needed. This
amounts to choosing the other reflection class. At length $i$
lift the formula of length $i-1$ by the same expression with one
more coordinate. Any two homomorphisms of the absolute Galois group
of $K$ lifting the same homomorphism into $D_{2^{i-1}}$ differ by a
homomorphism into the central kernel of order two. This is an
Artin--Schreier character of $K$, represented by a reduced $H_i$.
Adding $\V^{i-1}[H_i]$ implements it, with the new Artin--Schreier
solution added in the last coordinate. This also respects the sign
action since that coordinate has exponent two. One can align the
quotient maps by conjugation, and a change of generators preserving
the rotation subgroup lifts by taking an odd power of $\rho$ and
replacing $\tau$ by $\rho^a\tau$.
\end{proof}

Write $u_j$ for the upper jump of the order $2^j$ rotation character
over $E$, and put $m_j=(u_j+b)/2$. Use pole order zero for a regular
input or the zero polynomial. Let $h_i$ be the pole order of $H_i$.

\begin{prop}\label{jumps}
The jumps are given by
\begin{align}
 u_1&=\begin{cases} f& f\le b,\\2f-b& f>b,\end{cases}
 &m_1&=(u_1+b)/2,\notag\\
 m_j&=\max(2m_{j-1},h_j), &u_j&=2m_j-b\qquad (j\ge2).
 \label{rec}
\end{align}
In particular the least next jump over $E$ is $2u_j+b$.
\end{prop}

\begin{proof}
We give the calculation since a coordinatewise sign change in
characteristic two would lose the term involving $b$.
For $s\ge1$, $T_s$ is a polynomial in $y$ of degree $2^s-1$ with
leading coefficient one. Indeed over $\Z[y]$ its ghost equation
has right hand side $y^{2^s}-(y+1)^{2^s}$. All earlier terms
$2^i T_i^{2^{s-i}}$ have degree at most $2^s-2$, and the leading
coefficient on the right is $-2^s$. Reduce after dividing by $2^s$.
In Witt cohomology this gives
\begin{equation}\label{expand}
 C_l(H)\ \sim\ [H]+\sum_{s=1}^{l-1}
                   \V^s[H^{2^{s-1}}T_s(y)].
\end{equation}
Indeed $[H]\F T$ has Witt coordinates
$H^{2^s}T_s(y)^2$. A vector is the sum of its shifted
Teichm\"uller coordinates. For $s\ge1$ the unreduced term
inside the brackets is the square of the displayed one, and
$\F$ acts trivially on classes.

We use the cyclic conductor formula \cite[\S2, (3)]{OW} and
Herbrand's theorem for restriction \cite[Chapter IV]{Serre}.
In length $l$ a vector with coordinate pole bounds $D_s$ has
break at most $\max_{0\le s<l}2^{l-1-s}D_s$. To see the bound
before reduction, split it as a sum of shifted Teichm\"uller
vectors. In a single term, if the leading pole is even, remove
a leading square $P^2$ by writing $[X]=[X]-[P^2]+[P^2]$.
Replace the last summand in cohomology by $[P]$. The difference
has strictly smaller weighted bound by homogeneity.
If the leading pole is odd, the first jump is its order.
Splitting off the reduced principal part leaves a difference
with strictly smaller weighted bound, since every coordinate of
$[X+D]-[X]$ is divisible by $D$ and homogeneous of degree $2^s$.
Induction on the weighted bound thus proves the estimate and
gives equality for a single entry of odd pole order. A regular
vector has trivial class over the geometric local field.
The restriction of a character of break $a$ to $E$ has break at most
$\psi_b(a)=a$ for $a\le b$ and $\psi_b(a)=2a-b$ for $a>b$.
There is equality unless $a=b$ and a leading character cancels.
This follows by adjoining the quadratic character to the cyclic
character and using compatibility of upper numbering with quotients.
At $a=b$ for the first coordinate our choice of $B$ excludes
cancellation.

Suppose $H$ has positive odd pole order $h$. In length $l\ge2$ the
first term in \eqref{expand} has break at most
$\psi_b(2^{l-1}h)$. The $s$th summand has break
\[
 2^{l-1-s}\big(2^s h+(2^s-1)b\big)
       =2^{l-1}(h+b)-2^{l-1-s}b ,
\]
since its Teichm\"uller entry has odd pole order in $E$.
These numbers increase strictly with $s$. Thus if $h<b$ the last
summand dominates, and if $h>b$ the first dominates. For $H=B$
the resulting break is $2^{l-1}(u_1+b)-b$.

For $f=b$ let $a$ be the residue of $B/A$ and choose $c^2=a$ in
$k$. We justify carefully that the two leading terms cannot cancel.
Write $B=P^2+yQ^2$ in $E$, where $P,Q\in E$. More precisely,
one may take $P,Q$ with $\ord_E P=-b$ and $\ord_E Q=0$,
$\ol Q=c$, as follows. Since $A$ has odd order, $K=K^2+A K^2$.
Write $B=L^2+A Q^2$ in $K$, so $Q$ is a unit of residue $c$ and
$L$ has pole order $<b/2$ in $K$. Then $P=L+yQ$.
Consider $[B]-[P^2]$ in Witt coordinates. In coordinate $s$
its highest pole term is
$(P^2)^{2^s-1}y Q^2$. Indeed in
$[X+D]-[X]$ that coordinate is homogeneous of degree $2^s$ and
its linear term in $D$ is $X^{2^s-1}D$, by the ghost equation.
All other terms have smaller pole order. The pole orders
$(2^{s+1}-1)b$ are odd and give strictly increasing weighted
bounds. The class of $[P^2]$ has break at most $2^{l-1}b$.
For $s=l-1$ the leading coefficients of the tied terms, relative
to $y^{2^{s+1}-1}$, are $a^{2^s}$ and $a^{2^{s-1}}$.
Their sum is nonzero since $a\ne0,1$.

For a later input at index $i$ with $h_i>b$, its contribution at
level $j\ge i$ is $2^{j-i+1}h_i-b$, by the same calculation.
If $h_i\le b$, it contributes at most $b$ at $j=i$ and at most
$2^{j-i}(2b)-b$ thereafter, strictly below the first input's
bound. For a regular input these estimates follow directly from
\eqref{expand}. At each step the propagated maximum in the
$m$-coordinate is even, and a new positive $h_j$ is odd. This
excludes ties between competing maxima and proves \eqref{rec}.
\end{proof}

\begin{rem}
For $n=2$ one gets $m_2=\max(f+\max(b,f),h_2)$.
This is the last upper jump over $K$ in Weaver's formula
\cite[Corollary 5.18]{Weaver}, with the two other quadratic
conductors $f,\max(b,f)$. Normalizations of the last coordinate
can change it below the threshold.
\end{rem}

\begin{corollary}\label{strictjump}
In Proposition~\ref{step} the least next jump is $J_0=2U+b$.
For $a>0$ a given last step is obtained from one of jump $J_0$
by a central quadratic twist on the base whose reduced pole order is
$U+b+a$. It suffices to take the terms of $H_{l+1}$ of degree
$>U+b$.
\end{corollary}
\begin{proof}
Both $U$ and $b$ are odd. Apply \eqref{rec}, and use the central
difference of the two marked maps as in Lemma~\ref{form}.
\end{proof}

\section{Quadratic covers and the marked starting lift}\label{start}
We normalize $v(2)=1$ and work over finite extensions of $R$ as
needed. Write $\vp_s$ for compatible scales of rational valuation $s$,
with $\vp_1=2$. A finite part of the construction involves only
finitely many scales. We include all roots of unity in use. We use
the same letter for a parameter on a disc and, when convenient,
for its reduction.

Here and below we use the local different criterion for a cover with
the required separable residue extension at the vertical generic
point \cite[Proposition 6.2]{Obus}. The degree of the characteristic-zero
different bounds the special different from above. Equality gives a
smooth lift. For a faithful cyclic character of last special jump
$u$, with the proper quotients already smooth, the resulting test is
\begin{equation}\label{count}
             \#\{\text{geometric branch points}\}\ \ge\ u+1,
       \qquad\text{with equality precisely for good reduction}.
\end{equation}
Indeed in the conductor--discriminant formula the contributions of
the proper characters cancel. Each faithful character contributes
one per generic branch point and $u+1$ in the special fibre. We
count distinct points, regardless of their nontrivial inertia.
The same comparison for a biquadratic extension adds the three
quadratic counts.

\begin{lem}[Distances]\label{distance}
Let $R[[T]]/R[[X]]$ be a smooth lift with involution $\sigma$ and
special jump $b$. It has $b+1$ fixed points $A_i$, with distinct
images $x_i$. Then
\[
 \sum_{j\ne i}v(A_i-A_j)=1,\qquad \sum_{j\ne i}v(x_i-x_j)=2 .
\]
\end{lem}
\begin{proof}
The order of $\ol{\sigma T-T}$ in $k[[t]]$ is $b+1$. Weierstrass preparation
and the derivative $-1$ of a nontrivial involution at a fixed point in
characteristic zero give the first equality. The derivative assertion
follows by looking at the first nonlinear coefficient if the linear
coefficient is one. We may use $X=T\sigma T$ as a parameter on
the quotient. Its reduction has order two upstairs, so it generates
the invariant parameter ring by division and the degree. More generally
$X(T)-X(A)$ is a unit times $(T-A)(T-\sigma A)$ by division,
also at a double root. Distances downstairs are unchanged by an
invertible integral change of parameter. This gives the second equality.
\end{proof}

\begin{prop}[The three possible quadratic quotients]\label{klein}
A prescribed marked lift of any quadratic subextension of a local
biquadratic extension extends to a smooth marked biquadratic lift.
\end{prop}
\begin{proof}
Let $b$ be the jump of the given quotient. Choose the one of smaller
jump $f$ among the two other quadratic subextensions, with reduced
Artin--Schreier input $g(x)$. The third jump is $\max(b,f)$. Put
$t=(b+1)/2$, $h=(f+1)/2$ and $r=\min(t,h)$. We need the second
quadratic cover to share precisely $r$ of the first $2t$ branch points.

Order the $2t$ points so that each cluster cut out by a disc is
consecutive. Such an order is obtained by ordering the children at
each vertex. Colour alternate points red. For a red $x_i$ and any
cluster of size $q$ containing it there are at most
$\lceil q/2\rceil-1\le(q-1)/2$ other red points, with strict
inequality for the whole set. Integrating in the radius parameter
and applying Lemma~\ref{distance} gives
\[
                   \sum_{j\ne i,\ j\ {\rm red}}v(x_i-x_j)<1 .
\]
Take $r$ red points and, if $h>r$, adjoin $h-r$ new points of
sufficiently small equal positive valuation and distinct leading
coefficients. For the resulting $a_1,\ldots,a_h$ all the analogous
sums are still $<1$.

Lift $P=x^{2h}g(x)$ coefficientwise to a polynomial $\wt P$ of
degree $<2h$. There is a monic $H$ of degree $h$, reducing to $X^h$,
such that
\[
                        H(a_i)=2\sqrt{-\wt P(a_i)} .
\]
Indeed add to $\prod_i(X-a_i)$ the Lagrange interpolation polynomial
of the displayed values. The denominator of each term has valuation
$<1$. Consider the second quadratic character
\[
                         H^2+4\wt P .
\]
Dividing by $H^2$ at the vertical place gives precisely the desired
Artin--Schreier residue. Its branch count is at most $2h$, so
\eqref{count} forces equality. In particular all the prescribed
roots are simple. The product character has at most
$2t+2h-2r=\max(b,f)+1$ branch points. Equality is again forced.
The three different comparisons prove smoothness of the compositum.
The first character was unchanged. Identify the other generator
by its specified residual equation, choosing the compatible special
fibre isomorphism over the given quadratic marking. This is possible
also at the level of torsors, since the two projections determine
the marked biquadratic torsor.
\end{proof}

For the trivial quotient one can first lift a quadratic subextension
by $1+4\wt g(X)$ and use \eqref{count}. The argument works over
the given base. A change of parameter throughout this paper is a
choice of coordinate on a fixed ring.

\section{An extension of the given action with movable branch points}
\label{setup}
Write $R[[X]]\subset R[[T]]\subset R[[S]]$ for the base,
quadratic and full lower discs of Proposition~\ref{step}.
Thus $T$ is a parameter over which the rotation character
$\lambda$ of order $N=2^l$ is defined, and $\sigma$ is the
induced involution of the $T$-disc. Quotient discs are smooth.
Indeed the product of the translates of a parameter by a subgroup
reduces to order equal to the order of that subgroup. Division,
followed by the equality of degrees and normality, identifies its
power series ring with the invariant ring. By \eqref{count} there
are $U+1$ old rotation branch points on the $T$-disc. They occur in
free pairs. Over a fixed point the inertia in characteristic zero
would have to be cyclic and contain an element outside the rotations.
Such an element has order two, so the inertia intersects the rotations
trivially. There are $b+1$ fixed points, by Lemma~\ref{distance}.

\subsection{A normalization of the Kummer generator}
We give a unit argument in order to retain the actual reflection
in the given action. We use the following elementary lifting principle.
In a complete local power series ring over $R$ in $d$ variables,
$d$ equations with an isolated special solution at the origin have
a solution reducing to it after finite extension. The quotient modulo
the uniformizer has finite length. Thus the quotient is finite over
$R$ by completeness and lifting generators successively. Its dimension
is at least one by the height theorem. A horizontal component gives
the assertion. The same argument works with convergent integral
equations completed at a specified residual solution.

\begin{lem}[Norm of a unit]\label{unitnorm}
Every unit of $R[[X]]$ is a norm of a unit of $R[[T]]$ after a
finite extension of constants.
\end{lem}
\begin{proof}
Use $X=T\sigma T$ and $P(X)=T+\sigma T$. Then
$\ord_x\ol P=t=(b+1)/2$. Given a unit $U_0$, solve
\begin{equation}\label{unit}
                    C^2+PCD+XD^2=U_0,
              \qquad \deg C<t,\quad D\in R[[X]] .
\end{equation}
In characteristic two, degrees $0$ through $2t-2$ determine
$C_0,\ldots,C_{t-1}$ and $D_0,\ldots,D_{t-2}$ successively by
squares. Indeed at degree $q$ a mixed term uses indices at most
$q-t$, strictly below the index then being solved for in its
own series. The constant $C_0$ is nonzero. At degree $2t-1$
there is a separable quadratic for $D_{t-1}$, and the remaining
equations solve linearly for the next coefficients of $D$.
Choose one solution.

For precision, lift the first $2t-1$ unknowns as parameters about
this solution. Treat the part $X^{t-1}D_*$ of $D$ as an unknown
series. Project \eqref{unit} to degrees $\ge2t-1$ and divide by
$X^{2t-1}$. Modulo the parameter maximal ideal its derivative in
$D_*$ is multiplication by $\ol C\,\ol P/x^t$, a unit of $k[[x]]$.
Thus one solves successively in the powers of that ideal, in the
complete module of power series in $X$. The remaining $2t-1$
equations in the finite parameters have isolated special solution by
the triangular calculation, also over extension fields. The lifting
principle applies. Now $C+TD$ is the required unit.
\end{proof}

Choose an eigenvector $Z$ for the specified rotation with primitive
eigenvalue. Its $N$th power is meromorphic on the $T$-disc. Choose
opposite integer representatives for its horizontal orders modulo
$N$ on every old pair and zero off these pairs. This can be arranged
by multiplying $Z$ by a meromorphic function, by unique factorization
in $R[[T]]$ and splitting the finitely many horizontal divisors.
A constant extension and a scalar normalize the vertical order to zero.
The element $Z\tau Z$ is invariant under both generators. Its divisor
vanishes, since the chosen horizontal orders are opposite.
It is a unit on the base. Lemma~\ref{unitnorm} now gives a
further unit multiplier for $Z$ so that
\[
                        Z^N=A(T),\qquad \tau Z=1/Z.
\]
In particular no auxiliary horizontal divisor has been introduced.
For any meromorphic function $B$ on the base use
\begin{equation}\label{family}
              V^2=ZB(X),\qquad \tau V=B(X)/V,\qquad
              V^{2N}=A(T)B(X)^N .
\end{equation}
The rotation acts on $V$ by a primitive $2N$th root squaring to
the chosen eigenvalue. The extension has degree $2N$ over the
quadratic disc since doubling its character $\mu$ gives $\lambda$.
The displayed reflection squares to one, inverts the rotation and
restricts to the given reflection. The new rotation points come in
pairs over the odd orders of $B$ away from the old images and the
fixed images. At an old image a twist does not kill the lower
ramification. At a fixed image its pullback has even order.

\subsection{The reference character and the marking}\label{boundary}
Complete the fraction field of $R[[X]]$ at the vertical prime.
Its residue field is $k((x))$. The prescribed special cover has
a unique unramified lift here with its identification over the
given lower torsor. Subtract the two monodromies, this one and
\eqref{family} with $B=1$, using compatible pointed fibres over
the lower cover. The difference is a character into the central
kernel of order two. Represent it by a meromorphic $B$ on the
base, using density to relative precision $>2$ in the completed
field and the square criterion. This gives a \emph{reference}
extension, with the required marking and possibly too many new
pairs. We retain the reference at the vertical place by requiring
that the final quotient of the two twisting functions there be
a square \emph{on the base}. Its square root intertwines both
the rotation and the reflection formulas. Merely obtaining the
right jump of $\mu$ over the quadratic field would not suffice.

For later use, the corestriction of the rotation character to the
base satisfies
\begin{equation}\label{transfer}
                   \cor\lambda=\cor\mu=0.
\end{equation}
Indeed the group transfer of a rotation is its product with its
inverse and that of a reflection is its square. Restriction to a
completed base field gives the same identity, using the sum over
the places above it. Conversely, over a quadratic field extension,
two halves of $\lambda$ with zero corestriction differ by a
quadratic character from the base. The norm of a representative
of their difference is a square $c^2$. Divide by $c$ and use
Hilbert 90, observing that $u/\sigma u$ and $u\sigma u$ have
the same square class. This also works for meromorphic function
fields on a pair of closed discs.

\section{Depth and support on the two discs}\label{paths}

\subsection{Conventions and use on formal discs}
Write $\delta_\chi,\omega_\chi$ for the depth and the differential
of a cyclic character in the normalization of \cite{W,OW}. Use
geometric conductors throughout, with finite extensions of constants
for weak unramifiedness. We recall our inputs explicitly.
At a positive radius parameter $s$ upstairs, let $z$ be the residue
of a centred parameter divided by $\vp_s$. In this subsection
slopes use $s$ increasing towards the centre. The depth is continuous
piecewise affine with rational breaks. At positive depth its incoming
slope and its outgoing slope in a finite direction $z_0$ are
\begin{equation}\label{slopes}
            1+\ord_\infty\omega_\chi,\qquad
                         -1-\ord_{z_0}\omega_\chi .
\end{equation}
At zero depth the outgoing slope is the residual Swan conductor.
The incoming slope is the negative of the residual Swan conductor
at infinity. At positive depth the pole bound is
\begin{equation}\label{pole}
          -\ord_{z_0}\omega_\chi\le
             \#\{\text{branch points in direction }z_0\}.
\end{equation}
See \cite[Corollaries 5.11--5.15]{OW} and
\cite[Propositions 2.4, 2.6, 2.7]{Dang}. For the lower good cover
there is equality in all finite directions at positive depth.

Here are details allowing these inputs to be used with our formal
data. At a positive place one can truncate the unit part of a
meromorphic Kummer representative on a slightly larger closed disc.
Take relative precision greater than $r+1$ for order $2^r$. The
binomial series makes the error a $2^r$th power. The horizontal
factors in that disc are unchanged. For rational functions one can
place infinity in a direction containing no branch point and put the
whole finite branch locus inside a larger open disc, by a fractional
linear change and a dilation. The assertions about poles in a chosen
finite direction are intrinsic to its open disc. Alternatively,
on a disc containing no branch point a nonzero depth at its boundary
prevents the character there from being geometrically trivial.
Indeed triviality after a constant extension on the open disc
would imply depth zero on every smaller disc, contradicting
continuity at the boundary. On the smooth base the rank-one
vanishing cycles formula \cite[(2.13)]{Kinks} gives the same
bound. Its degree-zero term for extension by zero vanishes when
there is a puncture, and in the unpunctured case by geometric
nontriviality. Thus its left side is nonpositive.

For use at the root, we record a factorization argument. A cyclic
character of order dividing $2^r$ on the formal disc, unramified at
the vertical place, is represented up to powers by a rational
function supported in the open unit disc, with total divisor degree
zero there. Its residual jump at zero is unchanged. In fact any
meromorphic representative has the form
\begin{equation}\label{polar}
             cT^M\prod_i(1-a_i/T)^{m_i}U(T),\qquad
       v(a_i)>0,\quad U\in R[[T]]^\times,\quad U(0)=1 .
\end{equation}
First choose a polynomial unit in $T^{-1}$ giving the specified
vertical class. A reduced Artin--Schreier--Witt representative over
$k((t))$ defines a torsor on $\A^1_{t^{-1}}$. Lift it by finite
\'etale equivalence to $R\langle T^{-1}\rangle$, use Kummer theory
over the fraction field of constants and triviality of the Picard
group of the one-variable Tate algebra, and truncate the resulting
unit to precision $>r+1$. This introduces only factors of the
displayed negative kind, up to a scalar.

After division by that unit and removal of constants, the product
$T^M U_-U_+$ is a $2^r$th power at the vertical place. Here
$U_-\in1+\m_R T^{-1}R\langle T^{-1}\rangle$ and
$U_+\in1+TR[[T]]$. Then $2^r\mid M$ and $U_+$ is a $2^r$th power
in the formal ring. To prove this, first take squares. Modulo the
uniformizer the order forces $M$ even and $\ol U_+$ is a square.
Divide out the corresponding lifts. Whenever the product differs
from one first at valuation $q<2$, the leading sum of negative and
positive parts is a square in $k((t))$, by comparison with a true
square root. The two parts therefore have separate square roots
with the same restrictions on exponents. Divide them out separately
using units $1+\vp_{q/2}H$. The improvement terminates by
discreteness in a fixed field containing a true approximant in the
vertical completion. At valuation two the Artin--Schreier equation
splits likewise into its polar and regular parts. The polar solution
is a polynomial in $t^{-1}$ without constant term and the regular
one belongs to $tk[[t]]$. Above two the binomial series works
separately. Thus both units have square roots of the same kind.
Iterate, absorbing roots of unity into constants. This proves the
claim about \eqref{polar}. It gives the rational model for the
slope at the root and for the good lower cover. Equivalently, for
the latter one can propagate equality in \eqref{pole} from the
root. On an unsplit edge there is no other finite pole, so the
outgoing slope cannot decrease by the degree of a differential
on $\PP^1$. At a split an incoming slope equal to the total count
minus one forces equality in every finite direction.

At a common positive depth the forms add, and their cancellation
is equivalent to a strict drop. At distinct depths the larger
prevails. For a quadratic class represented by $1+\vp_q H$ with
$0<q<2$ and nonsquare reduction of $H$, the depth is $2-q$ and
the form is $\dd\ol H$. A unit with nonsquare reduction has depth
two and logarithmic form. At $q=2$ the residue is the
Artin--Schreier class of $\ol H$. In particular a Gauss unit has
quadratic depth $\le2-q$ for $0<q\le2$ precisely when it can be
approximated by a square to valuation $\ge q$, after finite
extension. At $q=2$ this is the unramified case, using the
lift $1+4J$ of a residual Artin--Schreier class. For $q<2$ there
is a strict version. See \cite[Propositions 5.2--5.3]{W}.

The residue fields $k(z)$ have $2$-rank one and nontrivial
Artin--Schreier cohomology. When using the fierce character results
of \cite{W}, first arrange weak unramifiedness by finite
extension of constants by Epp's theorem as in
\cite[\S\S2.2--2.3]{W}. In the almost constant extension of
\cite[Proposition 2.4]{W}, one may take the ambient compositum
of a constant extension and an unramified one. The latter changes
neither value group, so the constant extension already suffices
for weak unramifiedness. The constants are a complete
discretely valued field with perfect residue field, and weak
unramifiedness means that the value group does not increase.
One can then remove an unramified initial part. If the
inertia order of a character $\theta$ is $2^j$, lift the unramified
$2^j\theta$ through multiplication by $2^j$ using
Artin--Schreier--Witt theory of the residue field, and subtract
that unramified lift. The remainder has order equal to its inertia
order, hence is fierce, with purely inseparable residue extension
of that degree. This procedure
does not change positive depths or forms. An unramified character
pairs trivially with principal units by surjectivity of the residue
trace on the successive norm quotients. One can also lift the
unramified part through a further doubling when constructing a half.

\subsection{Three kinds of places}
From now on measure length by the increase of the radius parameter
$r$ \emph{on the base}. The following descriptions use normalized
coordinates $Z_1$ upstairs and $W_1$ downstairs, with residues $z,w$.
The symbol $Z$ without a subscript continues to denote the lower
eigenvector. On an invariant closed disc use
\[
       Z_1=(T-A_0)/\vp_s,\qquad W_1=Z_1\sigma Z_1,
             \qquad Z_1+\sigma Z_1=P(W_1).
\]
Here $A_0$ is in the disc. This is a quotient coordinate because
$(T-A_0)(\sigma T-A_0)$ is $X-X(A_0)$ times a unit in the base
ring. After scaling the change on the residual base line is affine.
The inverse image of the base disc is the invariant disc. Its
radius parameter is $2s$ in the original base coordinate. The trace
is an integral analytic function of $W_1$ by invariance and the
degree-two division. More explicitly, the product coordinate on
the unscaled quotient has a simple zero at $X(A_0)$ and is a
parameter there. Its normalized series in
$(X-X(A_0))/\vp_{2s}$ has unit linear coefficient and all higher
coefficients strictly small. It is thus an analytic coordinate
on the closed disc. For a disc about $A_0$ of radius parameter
$s$ the valuation of $X-X(A_0)$ is obtained by adding the
valuations of $T-A_0$ and $T-\sigma A_0$. These two factors
also show when the inverse image splits. We distinguish the
following cases.
\begin{enumerate}
\item On an invariant disc where $\sigma$ reduces to the identity put
$e=v(\sigma Z_1-Z_1)>0$. At the places used below, $e\le1$ and $w=z^2$.
For $e<1$ set $F(w)=\ol{P/\vp_e}$. Its zeros count the fixed
points. A zero of multiplicity $j_i$ accounts for $2j_i$ fixed
points in that direction, by reduction of $\sigma Z_1-Z_1$.
If $e=1$ we use the separate computation of Section~\ref{zero}.
\item At the transition to nontrivial residue action put $e=0$.
After scaling, $\sigma z=z+1$ and $w=z^2+z$. There are no fixed
points in this disc. Put $F=1$. Over each finite direction there
are two directions interchanged by $\sigma$.
\item On two disjoint conjugate discs work on one of them. The
map to the base is an isomorphism there. In fact if
$s_0=v(A_0-\sigma A_0)<s$, the product formula gives the
two discs of radius parameter $s$ above the base disc of
parameter $s+s_0$, and the normalized linear term on each
is a unit with all higher terms strictly small. Use the base coordinate
on this sheet, so $w=z$, and set $e=0$, $F=1$.
\end{enumerate}
In the second case, with a scale other than the one making the
translation one, write $w=z^2+cz$ and $F=c\ne0$. We use the
normalization with $c=1$ below. Scaling the upstairs coordinate
and its norm together makes this normalization without changing
the depth scales $\vp_s$ used for characters.

\subsection{Counts and slopes}
Put
\begin{equation}\label{effective}
       d=\delta_\lambda,\quad h=d+e,\quad
       g=\delta_\mu+e,\quad D=2d+e .
\end{equation}
We follow directions only while $d>0$ and $h<1$, stopping at the
first equality with either boundary. At the root put $d=e=0$.
An \emph{occupied} base direction contains an old image or a fixed
image. For such a direction let $m$ count old pairs, $2j$ count fixed
points and $\ell$ count new pairs. On a single sheet $m,\ell$ count
the corresponding individual points, and $j=0$. Put
\[
                     n_0=m+j,\qquad L=n_0-1 .
\]
Before the next separation of old or fixed images, or change of
type, we have
\begin{equation}\label{edge}
\begin{array}{c|ccc}
 & d'& e'& h'\\ \hline
 \text{invariant, identity on residue}&m-\tfrac12&j-\tfrac12& L\\
 \text{one sheet}&m-1&0&L .
\end{array}
\end{equation}
Indeed upstairs the old count is $2m$ or $m$ respectively.
Use \eqref{slopes} and equality in \eqref{pole}. The difference
$\sigma T-T$ has exactly the indicated fixed zeros, and dividing
by the radius scale subtracts one from its upstairs slope. This
also proves the formula just after the root, with
\[
         m=(U+1)/2,\quad j=(b+1)/2,\quad
         d=Ur/2,\quad e=br/2,\qquad L=(U+b)/2 .
\]
Just beyond a translation vertex one uses the single-sheet row.
No invariant segment with fixed points can continue past $e=1$
while containing such a point, by the derivative $-2$ of
$\sigma T-T$ there. Without fixed points $e$ decreases to zero.
A residue action of order two on the affine line in characteristic
two, if nontrivial, is a translation.

At positive depth of $\mu$ the right derivative satisfies
\begin{equation}\label{budget}
                         g'_+\le L+\ell ,
\end{equation}
using only points in the continuing direction. At a vertex on an
open edge where no point separates, $g'_-\le g'_+$, by
\eqref{slopes} and the absence of other poles. Thus $g$ is convex
on any such interval of positive depth. The next section proves
\begin{equation}\label{barrier}
                 2h\le g\le 2\qquad(0<d,\quad h\le1).
\end{equation}
Consequently if at most $L$ new positions are allowed on an edge,
equality $g=2h$ at one radius propagates to the right up to the
endpoint. Moreover all $L$ positions have to give distinct new
pairs and stay in the continuing closed disc up to the endpoint.
Indeed any loss would make the slope strictly smaller than $2L$.
The same conclusion follows from source equality by continuity
when its outgoing slope is $2L$.

At a vertex reached on such a path with $d>0$, index the occupied
directions by $i$ with coordinates $w_i$ and counts $m_i,j_i$.
Put
\begin{equation}\label{E}
   n_i=m_i+j_i,\qquad E(w)=\prod_i(w-w_i)^{n_i}.
\end{equation}
If $e>0$ then $e<1$ here. Equality in the pole bounds for $\lambda$
gives
\begin{equation}\label{lowerform}
  \omega_\lambda=A_1(w)\,\dd z,\qquad
  A_1(w)=\frac{c_1}{\prod_i(w-w_i)^{m_i}},\qquad
  \frac{A_1(w)}{F(w)}=\frac{c}{E(w)},\qquad c_1 c\ne0 .
\end{equation}
Indeed there are no finite zeros and the pole orders upstairs are
$2m_i$ in the inseparable case, or $m_i$ on each sheet. This
includes a translation vertex. We write the top form, whenever
of the indicated type, as
\begin{equation}\label{Wform}
                          \omega_\mu=F(w)W(w)\,\dd z .
\end{equation}
If $W$ has a pole of order $q$ at $w_i$, the outgoing slope of
$g$ is $q-1$. If $W$ grows as $w^a$ at infinity, the incoming
slope of $g$ is $-1-a$. These identities follow by inserting the
degrees of $F$ into \eqref{slopes} and adding $e'$. At a
translation vertex the incoming length is still twice the length
upstairs and $e'=-1/2$ on the incoming edge. The same formula
therefore applies.

\section{Corestriction and the differential on the quotient line}
\label{vertical}

\begin{lem}[Pullback of a quadratic twist]\label{pull}
At an invariant place with $0<e\le1$, let a base quadratic
character have depth $\beta$. If $\beta>2e$, the pullback has
depth $\beta-e$ and sends the form $H(w)\dd w$ to
$F(w)H(w)\dd z$. If $\beta\le2e$ the pullback has depth at most
$\beta/2$. At a translation vertex or on one sheet, positive
depth and the form pull back by the separable residue map.
\end{lem}
\begin{proof}
Use $W_1=-Z_1^2+P(W_1)Z_1$ and write $q=2-\beta$. For $0<q<2$
use a reduced representative $1+\vp_q J$. Expand the integral
$J$ as a convergent sum of terms
$\gamma_i(C_i^2+W_1 D_i^2)$ with $\gamma_0=1$, the other
$\gamma_i$ of strictly increasing positive valuations. This is
successive residue lifting using the basis $1,w$ over $k(w)^2$.
Use lifts of rational functions for $C_i,D_i$. Only finitely many
terms to the needed precision enter. Approximate by the square of
\[
               1+\sum_i\sqrt{\vp_q\gamma_i}\,(C_i+\sqrt{-1}Z_1D_i).
\]
The error has valuation at least $\min(q+e,1+q/2)$. If $q+e<1+q/2$
its first nonsquare term in grade $q+e$ is $zF\ol D_0^2$, as
$\dd\ol J=\ol D_0^2\dd w$. This proves the assertion in this range
and the bound in the other range. For $\beta=2$ use a unit $J$
without the initial one, dividing by the approximating square.
For $e<1$ the coefficient is now $F\ol D_0^2/\ol J$, giving the
logarithmic formula. The inequality also holds at $e=1$. An
unramified character stays unramified. The separable cases follow
by injectivity of residue differentials.
\end{proof}

\subsection{Testing the graded pairing}
We specify how we use the symbol calculation in \cite[\S3.2]{W}.
Use the functorial refined Swan conductor, with the scale factored
out. In a calculation detecting a form by Brauer symbols we first
extend the perfect residue constants, for the test only, to
$k^\dagger=k(q)^{\rm perf}$ for an indeterminate $q$. This is done
by extending Witt constants and retaining the same totally ramified
coefficient extension, then taking the Gauss completions. The
valuation index is one, the residue $2$-basis is unchanged, and
the leading horizontal differential pulls back injectively by
\cite[\S3.1.2(i), Proposition 3.5.8]{KLS}. Fierce extensions
stay fierce since their purely inseparable residue degree is
preserved. The quadratic diagram is still a field diagram, since $z^2=w$
remains purely inseparable of degree two on residues. Hence
corestriction commutes with this scalar extension by base change
for a finite separable field extension in characteristic zero.
The test is made after arranging weak unramifiedness for the
finitely many original characters, including their corestrictions.
All solutions of lifting equations are taken
over the original constants up to finite extension.

Indeed, over $k^\dagger(w)$ a nonzero differential can be multiplied
by a residue function to give $q\,\dd w/w$. Its symbol
$(\iota_1(q),W_1)$ is nonzero. The Artin--Schreier class of $q$
survives perfection, and $w$ is not a norm from the corresponding
constant quadratic extension of $k^\dagger(w)$, by its odd order
at zero. Reduction of a norm of a unit gives a norm in the residue
field. This proves the needed detection directly, and applies also
with $z$ in place of $w$. One should not assume that a Brauer test
using only the original algebraically closed residue constants
detects all horizontal forms. The calculation below uses the
pairing with arbitrary residue multipliers over the test field.

\begin{lem}[Transfer at a purely inseparable residue place]\label{core}
Suppose $0<d<1$, $e>0$ and $\omega_\lambda=A_1(w)\dd z$.
Choose $\eta$ with $2\eta=\lambda$ and depth $2d$. Then
$\cor\eta$ is quadratic of depth $2d$ on the base with form
\[
                              A_1(w)^2\dd w .
\]
\end{lem}
\begin{proof}
Existence follows from \cite[Lemma 6.4]{W}, removing and restoring
an unramified part as above. By \cite[Theorem 4.3]{W}
\[
 \omega_\eta=(g_0(w)+z g_1(w))\dd z,\qquad
 \CC\omega_\eta=\omega_\lambda,\qquad g_1=A_1^2 .
\]
Here $\CC$ is Cartier. By \eqref{transfer}, $2\cor\eta=0$.
Pair with principal units from the base. Above grade $2d$ the
pairing vanishes, by the projection formula and
\cite[Theorem 3.5]{W}. At grade $2d$, write $u\in k^\dagger(w)$ for the
residue of the unit parameter in $1-\vp_{2d}\wt u$. In the notation
of \cite[\S3.2]{W} the pairing upstairs is
\[
          \iota_2(u(g_0+zg_1)\dd z)
            =(\iota_1(uz(g_0+zg_1)),Z_1).
\]
The Artin--Schreier argument is equivalent to its square
$u^2w(g_0^2+w g_1^2)$, which comes from the base. Its unramified
lift is therefore a restriction. Applying corestriction and using
$\nr Z_1=W_1$ gives the base symbol
\[
   \iota_2\big(u^2(g_0^2+w g_1^2)\dd w\big)
                      =\iota_2(u g_1\dd w).
\]
The last equality is the Cartier identity of
\cite[Remark 3.4(ii)]{W}. Since $g_1\ne0$, the preceding test
detects the form. This proves the asserted depth and form after
the test extension. They already hold over the original constants.
Indeed the output is quadratic, and a nonsquare leading term over
$k(w)$ remains nonsquare over $k^\dagger(w)$, whereas a depth-zero
class stays unramified. Thus both its break and its positive
differential are detected after the test. In particular the calculation requires no comparison
between $d$ and $e$.
\end{proof}

\begin{prop}[The differential equation]\label{diff}
For $d>0$, $h=d+e\le1$, one has \eqref{barrier}, and
$\omega_\mu$ has the form \eqref{Wform}. With $'$ denoting
$\dd/\dd w$, it satisfies
\begin{equation}\label{eq}
\begin{array}{c|c}
        \text{depth range}&\text{equation}\\ \hline
         g=2h<2&W'=(A_1/F)^2\\
         2h<g<2&W'=0\\
         2h<g=2&W'+W^2=0\\
         2h=g=2&W'+W^2=(A_1/F)^2 .
\end{array}
\end{equation}
For $h<1$ every rational solution in the first row is realized in
the completed field by a half of $\lambda$ differing from $\mu$
by a quadratic twist from the base.
\end{prop}
\begin{proof}
First suppose $e>0$. With $\eta$ as in Lemma~\ref{core}, let
$\xi=\mu-\eta$. This is quadratic and $\cor\xi=-\cor\eta$.
In particular its norm class has depth $2d$. A character unramified
upstairs comes from an unramified character downstairs by invariance
of the separable category under purely inseparable residue extension.
Its quadratic corestriction is zero. Thus $\xi$ has positive depth.
A unit of nonsquare reduction $L+zH$ has norm of nonsquare reduction
$L^2+wH^2$ and would give depth two, also impossible. Write a
reduced representative as $1+\vp_q(L+Z_1H)$ with $0<q<2$,
$L,H$ integral on the base and $\ol H\ne0$. This decomposition
uses the valuation basis $1,Z_1$. Dividing its norm by the square
of $1+\vp_q L$, and replacing $H/(1+\vp_q L)$ by $H$, gives
\begin{equation}\label{normformula}
                  1+\vp_q P H+\vp_{2q} W_1 H^2 .
\end{equation}
If $q<e$ the last term gives depth $2-2q>2d$. If $q>2-2d-e$
both terms give depth strictly below $2d$. Hence
\[
                  e\le q\le2-2d-e,\qquad
                  \delta_\mu=\delta_\xi=2-q>2d .
\]
The form upstairs is $\ol H\,\dd z$. Set $W=\ol H/F$. At $q>e$
the differential in grade $2-q-e$ downstairs is
$\dd(F\ol H)=F^2 W'\dd w$. When $q=e$ it is
$\dd(F\ol H+w\ol H^2)=F^2(W'+W^2)\dd w$. Compare with
Lemma~\ref{core}, allowing the higher grade to vanish. This proves
the four rows.

For prescribed $W$ at $h<1$, take $q=2-2d-e>e$ and a
representative $1+\vp_{q+e}J$ of $-\cor\eta$ with
$\ol J=F^2W$. Indeed the first row gives the correct differential,
so a square adjustment achieves this reduction. Solve
\[
           (P/\vp_e)H+\vp_{q-e}W_1 H^2=J
\]
by Hensel's lemma, since $F$ is nonzero in the residue field. Its solution has
$\ol H=FW$.
The resulting quadratic character of $1+\vp_q Z_1 H$ added to
$\eta$ has zero corestriction and the prescribed form. The
Hilbert 90 observation after \eqref{transfer} gives the assertion.

For $e=0$ on one sheet the inequalities and equations follow
immediately from \cite[Theorem 4.3]{W} and
$(\CC(W\dd w)/\dd w)^2=W'$. A minimal half exists by
\cite[Lemma 6.4]{W}. The difference of the desired and actual forms
at that depth is exact, so it is obtained by a quadratic twist
using a primitive. At a translation vertex the forms of $\mu$ and
$\lambda$ are invariant under $z\mapsto z+1$ since inversion acts
trivially on differentials in characteristic two. Now $\dd w=\dd z$,
so the equations are unchanged. Make the same local minimal choice
with the requested invariant form upstairs. Its corestriction is
quadratic of depth $<2d$. Indeed restriction of that corestriction
is the sum with its translate and their leading forms cancel,
while restriction preserves positive depth. Correct it by a quadratic
norm of depth $<2d$ upstairs. For the unramified quadratic extension
of Gauss fields the norm surjects on each group of principal units
by successive trace lifting, so one uses a representative
congruent to one to valuation $>2-2d$. This gives a half with zero
corestriction, and again the difference descends.
\end{proof}

\section{Induction in one residue direction}\label{packet}
Choose an occupied direction at a vertex of positive depth with
$h<1$, or take the whole open disc at the root. Call this the
source for the current step. Use a translated and scaled base
coordinate $x$ in which the direction is $v(x)>0$, with $x=0$
at an old or a fixed image in it. In these sections $x$ is the
local coordinate in characteristic zero. Reset $r=0$ at the
source. On the first edge write
\[
              h(r)=h_0+Lr,\qquad S_r=2-2h(r),\qquad Y_r=\vp_r/x.
\]
At a positive source choose the affine residue coordinate to agree
with $w$ up to translation, with $w_i$ the chosen direction. At the
root use an actual parameter on the given base, with reduction the
chosen special parameter. The allowed changes are quadratic twists
in \eqref{family} by products of
\begin{equation}\label{pure}
                       1-\alpha/x,\qquad v(\alpha)>0
\end{equation}
and their inverses. These are ratios of linear factors with both
points in the direction. The compensating point costs no new pair.
We may use any even divisor modulo two in the direction, by pairing
its points this way. Constants can be absorbed.

\begin{prop}[Replacement in one direction]\label{replace}
Let a reference in \eqref{family} be given. At a positive source
suppose $d>0$, $g=2h<2$, and $W$ has a pole at $w_i$ of order
\begin{equation}\label{target}
                          2L+1+a .
\end{equation}
At the root suppose the marked vertical reduction is prescribed
as in Section~\ref{boundary}, with rotation jump $2U+b+2a$.
Here $a=0$ or $a$ is positive odd. Then changes \eqref{pure}
suffice to leave at most $L+a$ new pairs in the direction.
Their total quadratic twist on the base has depth $<2h_0$ at a
positive source, and is a square at the vertical place at the root.
In particular the whole source differential is retained in the
positive case.
\end{prop}

The last assertion follows from Lemma~\ref{pull}, since $2h_0>2e$
at a positive source. Equation \eqref{eq} explains \eqref{target}.
The leading odd pole has order $2n_0-1$, and any higher term has
even order. At the root use Corollary~\ref{strictjump}.

We prove the proposition by induction on $n_0$, treating the
single-sheet case first for fixed $n_0$. In each case the minimal
step $a=0$ precedes the strict step $a>0$. At a positive source
one can pass from a strict reference to a minimal one by removing
the higher even polar terms of $W$. Their sum times $\dd w$ has
a primitive consisting of odd inverse powers at $w_i$. Lift this
primitive $P_0$ in $x^{-1}$ and twist by $1+\vp_{S_0}\wt P_0$.
This is of type \eqref{pure} by factorization, and
Lemma~\ref{pull} gives the change. At the root use the twist of
Corollary~\ref{strictjump} lifted by $1+4\wt P_0$. In both cases
the inverse twist is the same quadratic class.

\subsection{Removing unwanted supports}
A product \eqref{pure} at the source reduces to one.
If of positive depth, its form is exact and supported only at the
chosen direction, with pole order at least two there. Indeed at
each square improvement below precision two its leading residue
is a polynomial in $1/x$ without constant term. If it is a square,
the same is true of its square root. This argument also holds at
the vertical place. At depth zero the representative there is
equivalent to a class with polynomial Artin--Schreier principal part.
The finite approximation argument of Lemma~\ref{approx} below
justifies the square improvements.

Suppose first that $L=0$ in the minimal case, necessarily at a
positive source. Remove every new pair in the direction using
\eqref{pure}. If the base difference had depth $\ge2h_0$,
Lemma~\ref{pull} would give the new $W$ a pole of order at least
two, since the original one has order one. Its outgoing slope
would be positive, contrary to \eqref{budget} with $L=\ell=0$.
This proves the minimal assertion here.

Suppose now $L>0$. Let $v_*$ be the first positive radius on the
edge where the occupied images separate, the translation vertex
is reached, $h=1$, or $d=0$ after being positive. It exists and
is rational by \eqref{edge}. The last possibility can occur only
for $m=0$ on the invariant edge. Stop at this vertex including
ties. Start with the minimal reference and remove all its new
pairs in the source direction with compensating point $x=0$.
Call the result $\mu_0$. Then allow arbitrary twists with even
total parity supported in $v(x)\ge t$, where $0<t\le v_*$.

\begin{lem}[Incoming bound]\label{incoming}
Every such member has $g'_-(t)\ge1$. At $d(t)>0$ its differential
$W\dd w$ is regular at infinity in the coordinate of that vertex.
\end{lem}
\begin{proof}
There is no separation of any support in the open interval $(0,t)$,
so $g$ is convex there. At a positive source, if the new $g$ is
larger than $2h_0$, its leading form comes from a pure base change
and has pole order at least two in $W$. If it is equal, \eqref{eq}
forces pole order at least $2L+1$. These give initial slopes at
least one. At the root, if the change is unramified, it again gives
a dihedral torsor on the vertical field with the same lower reduction.
Its jump is at least $2U+b$ by Proposition~\ref{jumps}, and the
initial slope of $g$ is at least $2L$. If the pure base change has
positive depth $\beta$, the leading odd degree of its polar
perturbation gives strictly positive right slope for the base
depth. For small positive $r$ the depth is $>2e(r)$, so this is
also the slope of $g$ by Lemma~\ref{pull}. This proves the bound.
The last assertion is the incoming formula after \eqref{Wform}.
\end{proof}

\begin{lem}[Realization with restricted support]\label{project}
At $0<t\le v_*$ with $d>0$, $h<1$, prescribe a solution of the
first row of \eqref{eq} such that $W\dd w$ is regular at infinity
and has finite poles only in occupied directions. It can be realized
from $\mu_0$ by twists of even total parity in the closed disc at
$t$, using only its occupied directions.
\end{lem}
\begin{proof}
If $g=2$ for $\mu_0$, then $W'+W^2=0$. Every nonzero rational
solution is logarithmic, with simple poles of residue one. This
follows by inspecting poles and the polynomial part. Its finite
poles are occupied by \eqref{pole} and the zeros of $F$, and
their number is even by Lemma~\ref{incoming}. Choose an old or
fixed image in each of these directions and twist by the product
of their linear factors. Lemma~\ref{pull} cancels precisely this
grade. We can therefore assume $g<2$.

Take the completed-field solution of Proposition~\ref{diff}. Its
difference from the current member is a base quadratic character,
of depth $<2$ by Lemma~\ref{pull}. Approximate it by a rational
function of the scaled affine base coordinate to relative precision
$>2$. Its reduction after scalar normalization is a square.
Thus in each residue direction, including infinity, there is an
even number of odd divisor points. Factor the class into products
of ratios within each direction. Each factor for a direction
reduces to one after normalization. If of positive depth, its form
has a pole only there, by the square argument for \eqref{pure}
in a coordinate sending that direction to zero. Consequently the
maximum positive depth of the factors cannot cancel, because their
differentials have disjoint pole sets.

Keep just the factors in occupied finite directions. The resulting
member satisfies Lemma~\ref{incoming}. Its $W\dd w$ has no pole
outside the occupied directions by \eqref{pole}, since every zero
of $F$ is occupied. The same is true of the prescribed form.
If the discarded part had depth $\ge2h$, its leading base form
would have a pole outside that set. By Lemma~\ref{pull} division
by $F$ recovers that leading form when comparing the two members,
whether or not the discarded part dominates the target. This is
impossible, including at infinity. Hence the discarded part has
depth $<2h$ and all the specified data hold.
\end{proof}

\section{Starting at a vertex of positive rotation depth}\label{positive}
For the minimal case with $L>0$ we need a member obtained from
$\mu_0$ by even twists within $v(x)\ge v_*$, with at most $L$
new pairs there, such that
\begin{equation}\label{initial}
                   g(v_*)=2h(v_*),\qquad g'_-(v_*)=2L .
\end{equation}
Then equality holds immediately to the left, by piecewise affinity.
For clarity, the rules at a simultaneous event are given in order
of priority below. The last two rows use the induction of
Proposition~\ref{replace}.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Condition at $v_*$ & Construction & New pair bound\\
\midrule
$d=0$ (including $e=1$) & Norm on the closed disc, \S\ref{zero} & $j-1=L$\\
$d>0$, $h=1$ & Critical polynomial \eqref{ric} & $\deg Q=L$\\
$d>0$, $h<1$, several directions & Split by \eqref{split} & $\sum_i n_i-1=L$\\
$d>0$, $h<1$, translation only & Continue on one sheet & $m-1=L$\\
\bottomrule
\end{tabular}
\end{center}
In this section $d(v_*)>0$.

\subsection{Separation before the critical depth}
Suppose $h(v_*)<1$. With $E,c$ as in \eqref{E}--\eqref{lowerform},
choose one occupied direction $w_0$ and prescribe
\begin{equation}\label{split}
                     W=\frac{c^2(w-w_0)}{E^2}.
\end{equation}
It has derivative $c^2/E^2$, incoming slope $2L$ and poles of
orders $2n_i-1$ at the chosen direction and $2n_i$ at all others.
Apply Lemma~\ref{project}. Apply Proposition~\ref{replace}
inductively to the resulting reference in each direction, with
$a=0$ in the chosen direction and $a=1$ in the others. Each
change preserves the entire differential at this vertex, and the
directions are disjoint. At a genuine split $n_i<n_0$. If there
is only one direction we must be at the translation vertex, and
its continuation is on a single sheet, already treated at this
$n_0$. The total bound is
\[
                (n_{\mathrm{chosen}}-1)+
                \sum_{i\ne\mathrm{chosen}} n_i=n_0-1=L.
\]
This gives \eqref{initial}.

\subsection{The critical vertex}
Now $h(v_*)=1$. This case takes priority over a simultaneous
separation or translation. We have $\deg E=L+1$ with $E$ monic.

\begin{lem}\label{critical}
There is a monic polynomial $Q$ of degree $L$ satisfying
\begin{equation}\label{ric}
                         (EQ)'+c^2=Q^2 .
\end{equation}
It is squarefree and coprime to $E$.
\end{lem}
\begin{proof}
The degree $2L$ equation holds identically. The other even degrees
give $L$ equations in the $L$ remaining coefficients of $Q$.
Their quadratic parts are the individual squares, and the rest
are affine linear. After homogenization they have no common
point at infinity. The projective dimension theorem gives a
common solution over $k$. A multiple root of $Q$, or a common
root of $E,Q$, would force $c=0$.
\end{proof}

Set $W_*=c^2/(EQ)$. Equation \eqref{ric} gives the last row of
\eqref{eq} and the growth at infinity gives \eqref{initial}.
The difference $W_*-W_{\mu_0}$ solves $J'+J^2=0$. Its finite
poles are simple of residue one, at the roots of $Q$ and possibly
in occupied directions. There are evenly many poles since the
differential is regular at infinity by Lemma~\ref{incoming}.
Choose a lift of each root of $Q$ and one old or fixed image
for each remaining pole. The product of their linear factors is
an even twist in the closed disc. Lemma~\ref{pull} gives the desired
change of form, with exactly $L$ new pairs. This proves
\eqref{initial} at the critical vertex of positive rotation depth.

\begin{rem}\label{interior}
At an arbitrary interior radius $0<t<v_*$ the same construction
as \eqref{split}, with all occupied images in one direction, gives
a comparison member of $g(t)=2h(t)$ with both slopes $2L$.
Its changes from $\mu_0$ are supported strictly beyond $t$.
No point count is imposed on this comparison.
\end{rem}

\section{A disc with only fixed points at depth zero}\label{zero}
It remains to prove \eqref{initial} if $d(v_*)=0$. Necessarily
$m=0$, $j=L+1\ge2$, and $0<e\le1$. This includes simultaneous
separation of fixed images and the tie $h=1$. We work on the
\emph{whole closed disc} at $v_*$. Centre at an actual fixed point
and use $W_1=Z_1\sigma Z_1$ as before. Put
\[
      P=\vp_e P_1,\qquad F=\ol{P_1},\qquad f=[w^j]F .
\]
Here $\deg F=j$ and $f\ne0$. Indeed $\sigma Z_1-Z_1$ has $2j$
zeros counted on the closed disc. Its reduction after division by
$\vp_e$ is $F(z^2)$ for $e<1$ and $F(z^2)+z$ for $e=1$.
The distinguished degree gives the assertion, without any condition
on the roots of $F$.

\subsection{The unramified part}
The character $\lambda$ extends to a finite \'etale torsor on the
integral closed $Z_1$-disc after finite extension. There is no
horizontal branch and at the generic point of the special fibre it
is unramified, so this follows from purity on the regular ring
$R\langle Z_1\rangle$. Its residue is unramified at every finite
point of the affine line and has Swan conductor one at infinity
by the incoming upstairs slope $-1$. Thus its geometric image
has order two and the residue is represented by a nonzero linear
Artin--Schreier polynomial in $z$. Indeed a nontrivial one-point
cyclic cover has full inertia at infinity, and order at least four
would have last jump at least two. As $w=z^2$ we may equivalently
write it as the pullback of the class of $c_0w$, $c_0\ne0$.
Lift the latter to an unramified character $\lambda_0$ on the
integral $W_1$-disc, and lift it through doubling there by
Artin--Schreier--Witt theory and finite \'etale lifting.
Restriction of this half gives $\eta$ with
\begin{equation}\label{unramified}
                   2\eta=\lambda,\qquad \cor\eta=\lambda_0 .
\end{equation}
These are identities on the meromorphic fields of the closed discs.

\subsection{A polynomial norm equation}
Set $C=c_0/f$ and choose a unit lift $\wt C$. Put
\[
     \kappa=4\wt C/\vp_e,\quad
     \epsilon=\ol{4/\vp_{2e}}=
      \begin{cases}0&e<1,\\1&e=1.\end{cases}
\]
Seek a monic $H$ of degree $j-1$ and a polynomial $L_1$ of degree
$<j-1$, both integral in $W_1$. Put $B_1=H-2L_1$. We want
\begin{equation}\label{normlift}
 \nr(B_1+\kappa Z_1)=B_1^2+\kappa P B_1+\kappa^2 W_1
                     =H^2(1+4J),\qquad J\in R\langle W_1\rangle,
 \quad \ol J=c_0w+t_0
\end{equation}
for some $t_0\in k$. The left hand side minus $H^2$ is divisible
by four. Divide that difference by four and set its remainder
modulo $H^2$ equal to zero. These are $2j-2$ integral analytic
equations in $2j-2$ unknown coefficients. Division by a monic
polynomial with bounded coefficients is bounded on the Tate
algebra, also with the coefficients as parameters. The residual
equations are exactly
\begin{equation}\label{resnorm}
   L_1^2+HL_1+CFH+\epsilon C^2 w=(c_0w+t_0)H^2
\end{equation}
where now the letters denote the residual polynomials. The quotient
has this form by its degree and leading coefficient.

\begin{lem}[The finite special fibre]\label{factor}
Equation \eqref{resnorm} has a nonempty finite set of geometric
solutions in the specified degrees, for either value of $\epsilon$.
\end{lem}
\begin{proof}
Write $P_0=L_1+CF$. Introduce the affine line with coordinate $y$
and $y^2+y=c_0w+t_0$. Equation \eqref{resnorm} says
\begin{equation}\label{asnorm}
         (P_0+yH)(P_0+(y+1)H)= C^2(F^2+\epsilon w).
\end{equation}
Translate $y$ by a constant to use a fixed line $u^2+u=c_0w$.
Then $P_0+yH=P_*+uH$, with $P_*=P_0+sH$ for some $s\in k$.
As a polynomial in $u$ the factor has degree $2j$ and prescribed
leading coefficient $Cf/c_0^j$. It divides a fixed nonzero polynomial
of degree $4j$, so there are finitely many choices, even when that
polynomial has multiple roots. The decomposition in the basis
$1,u$ is unique. Because $H$ is monic of degree $j-1$, the coefficient
of $w^{j-1}$ in $P_*+CF$ determines $s$ uniquely, and then
$t_0=s^2+s$. This proves finiteness.

To construct a factor, split $C^2(F^2+\epsilon w)$ over $k$
and for each root, with repetitions, choose either of its two
preimages on the $u$-line. Form the polynomial with these $2j$
roots and the specified leading coefficient. Its product with its
translate by one is the right side of \eqref{asnorm} by roots
and leading coefficients. Write it as $P_*+uH$. Then
$\deg P_*=j$, $[w^j]P_*=Cf$, $\deg H\le j-1$. Comparing
$w^{2j-1}$ in the norm gives
\[
               Cf\,h_*+c_0 h_*^2=0,\qquad h_*=[w^{j-1}]H .
\]
Thus $h_*\in\{0,1\}$. Changing one chosen preimage to its translate
changes the coefficient of $u^{2j-1}$ by the nonzero leading
coefficient. Since $[w^j]P_*$ is fixed, this changes $h_*$.
Choose the factor giving $h_*=1$. Now choose $s$ as above and
put $L_1=P_*+sH+CF$. It has the required degree and solves
\eqref{resnorm}.
\end{proof}

The lifting principle preceding Lemma~\ref{unitnorm} gives
\eqref{normlift}. Consequently the character
\begin{equation}\label{disccomparison}
               \mu_*=\eta+\cl_2\big((B_1+\kappa Z_1)/B_1\big),
\end{equation}
where $\cl_2$ denotes a quadratic Kummer class, has double
$\lambda$ and zero corestriction. Indeed the norm class in
\eqref{normlift} is exactly $\lambda_0$ by its \'etale equation
and residue, since constants are Artin--Schreier trivial.
The numerator has only even zeros on this disc. Its norm has
even zeros, and at a free fibre the numerator cannot vanish at
both points because their values differ by $\kappa(Z_1-\sigma Z_1)$.
At a fixed point the order of a norm downstairs equals the order
upstairs. Thus only the denominator can contribute new pairs,
at most $j-1=L$ of them. The depth and form at the vertex are
\begin{equation}\label{zeroform}
                  \delta_*=e,\qquad
                  \omega_*=\frac{C}{\ol H(w)}\dd z .
\end{equation}
Indeed $v(\kappa)=2-e$ and the reduced perturbation is
$Cz/\ol H(w)$. Its differential is nonzero. The coefficient
grows as $w^{1-j}$, giving incoming slope $2j-2=2L$ for $g$
when the form is realized by a global member.

\subsection{Returning to the allowed twists}\label{parity}
Compare \eqref{disccomparison} with $\mu_0$ on the closed disc.
Their difference is the restriction of a base quadratic class $J_0$
by \eqref{transfer} and Hilbert 90. Factor it into a product
of linear factors at the odd divisor points in the closed disc
and an analytic unit, up to squares and a constant. Here one
can factor in $W_1$ or in the original scaled affine coordinate
since the change is an analytic isomorphism on this disc.
All odd divisor points outside the fixed images give new pairs
for $\mu_*$, hence there are at most $L$ such points.

We first check that the total number of odd points is even.
For any member in Lemma~\ref{incoming} at the present endpoint,
continuity gives $\delta_\mu\ge e$. Its differential is
$G(w)\dd z$ since it differs from $\eta$ by a quadratic character
and $\delta_\mu\le2-e<2$. If $G$ grows as $w^u$, then
\begin{equation}\label{incomingzero}
                 g'_-=j-1-u,\qquad u\le j-2 .
\end{equation}
This is \eqref{slopes} with the incoming slope of $e$ added.
If total parity were odd, the normalized residue $J_b$ of $J_0$
would have logarithmic derivative $\ell_b=J_b'/J_b$ with leading
term $1/w$ at infinity. The base depth would be two. For $e<1$
the pullback would dominate \eqref{zeroform}, giving $G=F\ell_b$
for $\mu_0$, of growth $j-1$, a contradiction.

For $e=1$ the coefficient of the pullback in grade one is
\begin{equation}\label{tie}
                    F\ell_b+\sqrt{\ell_b+w\ell_b^2}.
\end{equation}
In fact write $J_b=A_2^2+wB_2^2$. In the calculation of
Lemma~\ref{pull} the mixed term of the first square now contributes
$A_2B_2/J_b$ in addition to $F B_2^2/J_b$. Higher terms in the
residue expansion contribute strictly later. This gives \eqref{tie}.
For odd parity its first summand grows as $w^{j-1}$, while the
second decays. Addition to \eqref{zeroform} again contradicts
\eqref{incomingzero}. This proves even parity.

Use just the linear factors in the original affine coordinate
to change $\mu_0$, so that Lemma~\ref{incoming} applies. Its
remaining difference from $\mu_*$ is the pullback of an analytic
unit. Such a unit has base depth $\beta<2$ and, if $\beta>0$,
a polynomial differential $D_0(w)\dd w$ by separate square
improvement on the disc. If $\beta>2e$, its pullback would
dominate \eqref{zeroform} and give $G=FD_0$, contradicting
\eqref{incomingzero}. For $\beta=2e<2$ the grade $e$ coefficient
is
\[
                             FD_0+\sqrt{D_0}.
\]
This follows by keeping the linear term in the approximating
square of Lemma~\ref{pull} at $q+e=1+q/2$. The first summand has
degree $\ge j$ and dominates the second at infinity. This again
contradicts \eqref{incomingzero}. Thus $\beta<2e$ and the unit
has pullback of depth $<e$. The member made from the linear factors
alone satisfies \eqref{zeroform}, hence \eqref{initial}. This
completes the starting construction at every possible first vertex.

\section{Moving the starting character to the source}\label{move}
We give the transfer argument, adapting the finite projection and
annulus arguments of \cite{DO,OW} to the quadratic base. The
variable in the coefficient equations is always on the base.
We continue to suppose $L>0$ and $a=0$.

\begin{lem}[Finite projection]\label{finite}
In a closed unit polydisc with coordinates $y,x_1,\ldots,x_N$
over a complete discretely valued field impose $N$ analytic equations.
If the zero locus is nonempty and all $|x_i|<1$ at every point over
every finite extension, then projection onto the $y$-disc is finite
and surjective.
\end{lem}
\begin{proof}
Let $A$ be the quotient affinoid algebra. The element $1-x_i u$
is a unit in $A\langle u\rangle$ by the affinoid Nullstellensatz.
Its inverse gives $x_i^j\to0$ in the quotient norm. Choose $D$
so that each $x_i^D$ has a representative of norm at most a common
$\theta<1$. In any series keep monomials with every $x_i$-exponent
$<D$ and partition the rest by the first exponent at least $D$.
Substitution of the small representatives and iteration give
convergent expressions in finitely many monomials over the
one-variable Tate algebra in $y$. This proves finiteness. The height
theorem gives dimension at least one. Since every nonzero ideal
of the one-variable algebra has quotient of dimension zero, the
map from it is injective. Apply lying over. We use the standard
Tate algebra and rigid point facts as in \cite{Conrad}.
\end{proof}

\begin{lem}[Finite square approximation]\label{approx}
At a Gauss place suppose a unit $F_0$ can be approximated by a
square to valuation $\ge B$ for $0<B\le2$, or $>B$ for $0\le B<2$.
\begin{enumerate}
\item If $F_0$ is analytic in a unit disc variable, $F_0(0)=1$
and $v(F_0-1)>0$, use a polynomial square root approximant
$H$ with $H(0)=1$ and $v(H-1)>0$.
\item For a Laurent polynomial supported in $[-2M,2M]$ use an
approximant supported in $[-M,M]$.
\end{enumerate}
\end{lem}
\begin{proof}
Start with one or zero, respectively. If the current square misses
the target at valuation $q<2$, comparison with a successful
approximant $H_*$ gives $v(H-H_*)=q/2$. The leading error after
scaling is a square whose root has the asserted support. Lift
this root multiplied by a scale of value $q/2$ and add it to $H$.
The valuation strictly increases. It belongs throughout to the
discrete group of a fixed field containing the scales and the
successful approximant in its completion. This proves termination.
The same argument works on the formal boundary for polynomials
in the reciprocal coordinate, since squares in $k((x))$ have
only even exponents.
\end{proof}

\subsection{The family and its low coefficients}
In the member \eqref{initial} all $L$ positions must be actual
new pairs by equality immediately to the left and \eqref{budget}.
Keep all twists at old and fixed images unchanged. Allow the $L$
new positions to vary in $v(x)\ge v_*$ over finite extensions.
Use
\begin{equation}\label{positions}
              B_{\boldsymbol\alpha}=\prod_{i=1}^L(1-\alpha_i/x)
\end{equation}
with the compensating factor included in the fixed part as needed.
The change between members is the ratio of these products. Write
$g_{\boldsymbol\alpha}$ for the resulting function.

\begin{lem}[Low coefficients]\label{low}
Suppose $0<s<v_*$ and $g_*(s)=2h(s)$ for a member $B_*$.
Choose $s<b_1<v_*$ and $N_1\ge L$ with $2N_1(b_1-s)>S_s$.
Given targets $t_q$ of valuation $>S_s$ for $1\le q\le 2L$,
one can solve
\begin{align}
 R_1&=(B_{\boldsymbol\alpha}/B_*)H^2,\qquad
             H=1+\sum_{i=1}^{N_1}h_i Y_{b_1}^i,\label{lowR}\\
 [Y_s^q](R_1-1)&=t_q &&(1\le q\le2L),\notag\\
 [Y_s^{2i}](R_1-1)&=0 &&(L<i\le N_1)\notag
\end{align}
with $v(\alpha_i)\ge v_*$, $v(h_i)>0$ and $v_s(R_1-1)>S_s$.
Here $v_s$ denotes the Gauss valuation in $Y_s$.
\end{lem}
\begin{proof}
First allow $v(\alpha_i)\ge b_1$, $v(h_i)\ge0$, and multiply
all targets by $y$ in the closed unit disc. There are $L+N_1$
equations. The initial member with $H=1$ works for $y=0$.
All coefficients are integral in $Y_{b_1}$, so in $Y_s$ a
coefficient of degree $q$ has valuation at least $q(b_1-s)$.
If the smallest nonconstant valuation $b'$ is $\le S_s$, its
largest attaining degree $q_*$ is odd and $>2L$ by the rows.
Just to the right of $s$ this term alone leads, giving base depth
\[
                 2-b'+q_*(r-s)>2h(r).
\]
It is above $2e(r)$, so Lemma~\ref{pull} makes this the new $g$,
as the starting member has equality up to $v_*$. The slope
$q_*>2L$ contradicts \eqref{budget}. Thus $v_s(R_1-1)>S_s$.

By Lemma~\ref{pull} the new member has equality at $s$. The
propagation after \eqref{budget} forces $v(\alpha_i)\ge v_*$.
The position ratio therefore reduces to one in $Y_{b_1}$. The
even rows force $\ol H=1$ by Frobenius. Indeed the low targets
still vanish after scaling to $Y_{b_1}$ since
$S_s\ge2L(v_*-s)$. Now all normalized unknowns are strictly
inside their discs. Apply Lemma~\ref{finite} at $y=1$.
\end{proof}

\subsection{Rationality of the infimum}
\begin{lem}\label{inf}
The infimum $\gamma$ of radii $0<r<v_*$ at which some member of
\eqref{positions} with $v(\alpha_i)\ge v_*$ satisfies $g=2h$
is rational. The radii in the defining set are rational and
all finite extensions are allowed.
\end{lem}
\begin{proof}
The set contains an interval of rational radii immediately to the
left of $v_*$. Assume $\gamma$ irrational, hence interior. We
use the smooth \emph{given} lower disc to find an annulus over a
neighbourhood of $\gamma$. Let $S$ be its parameter translated to
a point above $x=0$, after finite extension. The Gauss valuation
of $x=x(S)$ at $v(S)=t>0$ is
\[
                  r(t)=\min_{i\ge1}\{v([S^i]x)+it\}.
\]
It increases strictly from a value $\le0$ to infinity. Indeed
$x$ is a scaled translated base parameter whose unscaled
reduction has order $2N$ in $S$. At an irrational image value
one monomial leads, since ties occur at rational parameters.
Choose a rational closed subannulus with the image containing
$\gamma$ in its interior on which $r(t)=a_0+b_0t$, $b_0>0$,
and $0<r(t)<v_*$. The scaled residue is a nonconstant monomial
at every rational $t$ there. This restricts to the indicated
Gauss place on the base. In fact a polynomial in the normalized
base coordinate has its Gauss norm after substitution, because
a nonconstant monomial in the scaled residue of $S$ is
transcendental over $k$. The place on the quadratic disc is
the invariant one or one of the two conjugate places. The two
give equal depths by inversion. The place on the lower curve is
the $S$-Gauss place just chosen. Completion there is also the
corresponding finite local factor over the completed quadratic
field. To see this, rational functions in $S$ are dense for this
Gauss valuation, and series in the original parameter converge
on the smaller closed discs. The construction requires no
assumption that the entire rotation group is the local
decomposition group.

Write $d_i$ for the depths on the quadratic disc of the lower
rotation characters of orders $2^i$, $1\le i\le l$, using depth
zero for any locally trivial or unramified layers. Shrink the
annulus so these are affine functions. Put
\[
                       E_0=\sum_{i=1}^l 2^{i-l-1}d_i .
\]
The depth of the final quadratic character on the lower disc is
$\delta_\mu-E_0$ by the inverse Herbrand formula
\cite[\S7.1, (10)--(11)]{W}. To see the applicability, restrict
to the local decomposition group and pass through the unramified
part. If the remaining lower inertia has order $2^j$, then the
top inertia has order $2^{j+1}$ because doubling the top character
gives the lower one and $d>0$. The lower positive breaks in order
are $b_i=d_{l-j+i}$ for $1\le i\le j$, with $b_j=d$. Putting
$b_0=0$, the last quadratic break over the lower curve is
\[
     \sum_{i=1}^{j}2^{i-j-1}(b_i-b_{i-1})+\delta_\mu-b_j
                       =\delta_\mu-E_0 .
\]
Here $\delta_\mu\ge 2d+e>d$, so we are on the last interval
of the inverse Herbrand function. Since $E_0<d$ and $D<2$,
we have $0<D-E_0<2$ on the chosen annulus.

Write the last radicand of \eqref{family} on this annulus as
$A_* B_{\boldsymbol\alpha}$, with the whole fixed part in $A_*$.
No point of this open edge contains a zero or pole of $Z$.
All its horizontal orders lie over old points. Even orders of the
fixed base twist away from the listed positions can be removed
by squares by Weierstrass preparation. Thus $A_*$ and its inverse
are analytic on the closed annulus. Its valuation is
rational affine on a smaller closed annulus about the irrational
value, by Laurent expansion. The variable factor has valuation
zero. Normalize to a Gauss unit by dividing by a scalar of the
appropriate valuation, which is a square after finite extension
at any specified $t$. Equivalently introduce a parameter $u$ with
$v(u)=t$ and divide by $\vp_a u^b$ for the fixed affine valuation
$a+bt$. Uniformly approximate the normalized radicand to valuation
$>2$ by a Laurent polynomial $P_M(S)$ in degrees $[-2M,2M]$.
This uses uniform convergence for the finitely many analytic
functions $A_* x^{-i}$, bounded positions and the bounded
normalization. Its coefficients are analytic in the positions
and $u^{\pm1}$.

By the lower bound and Lemma~\ref{approx}, equality is equivalent
to the existence of $H_0=\sum_{|i|\le M}h_i S^i$ with
\begin{equation}\label{ann}
  v(h_i)+it\ge0,\qquad
  v([S^i](P_M-H_0^2))+it\ge2-D(r(t))+E_0(r(t))
\end{equation}
for all relevant indices, after finite extension. The bounds give
a strict affinoid in the positions, $u$ and the $h_i$. Indeed all
variables are bounded and clearing the rational denominators in
an inequality $v(c)\ge a'+b't$ gives
$|\vp_{-Na'}c^N u^{-Nb'}|\le1$ for a common denominator $N$.
This affinoid is nonempty. The maximum of $|u|$ occurs at a point
over a finite extension by the maximum modulus principle. Its
image is a rational minimum of $r$ on this neighbourhood, which
must be $\gamma$ by \eqref{ann}. This is a contradiction.
\end{proof}

\subsection{Recovering the specified reference}
At the rational $\gamma>0$ choose the comparison of
Remark~\ref{interior}. If $\gamma=0$ take the minimal reference
itself. Its depth function $g$ equals $2h$ immediately to the
right of $\gamma$, by its slope. Choose $s>\gamma$ close enough
that this holds near $s$ and every point in the change from
$\mu_0$ to the comparison lies strictly beyond $s$. A member
$B_*$ attains equality strictly before $s$ by the infimum property,
hence on a neighbourhood of $s$ by propagation.

At $s$ the two $W$ are monomials in the translated residue
coordinate with pole order $2L+1$. Indeed their differentials
have no other finite pole after division by $F$, and both slopes
of $g$ are $2L$. Their coefficients agree by the first row of
\eqref{eq}. The base difference therefore has depth $<2h(s)$
by Lemma~\ref{pull}. It is a product of ratios \eqref{pure}
supported strictly beyond $s$, with an analytic representative
in $Y_s$ reducing to one. By Lemma~\ref{approx}, divide it by
an analytic square to obtain $R_2(0)=1$, $v_s(R_2-1)>S_s$.

Match all its coefficients through $2L$ in Lemma~\ref{low}.
Scaling both tails back to $Y_\gamma$ gives
\[
                   v_\gamma(R_1/R_2-1)>
                   S_s+2L(s-\gamma)=S_\gamma .
\]
If $\gamma>0$ the new member has the same form as the comparison
at $\gamma$, hence the same incoming slope $2L$. This gives
equality just to its left, contradicting the infimum. Thus
$\gamma=0$. The inequality preserves the prescribed data at a
positive source. At the root it gives precision $>2$ on the
base, so the total difference is a square at the vertical place.
This proves the minimal assertion of Proposition~\ref{replace}.

\section{An arbitrary increase of the last jump}\label{large}
Let $a>0$ be odd. Starting with the required strict reference,
pass to the minimal reference as in Section~\ref{packet} and apply
the minimal assertion. Write
\[
             M=2L+a,\qquad l_*=L+a,\qquad p_*=(a-1)/2 .
\]
The change still needed at the source is represented, up to base
depth $<2h_0$ or a vertical square, by
\begin{equation}\label{strictinput}
                        1+\vp_{S_0}\wt P_0(1/x),
\end{equation}
where $\wt P_0$ is an integral polynomial of degree $M$ with only
odd positive powers. Its leading coefficient is a unit. At the
root $M=U+b+a$, which explains the factor two in the jump
increase. The argument allows $L=0$.

List the $L$ positions of the minimal solution and pad by $a$ zeros
to obtain $\boldsymbol\alpha^*$. For $L>0$ the full count follows
by propagation, and for $L=0$ the list was empty. Use the ratio
of products \eqref{positions} of length $l_*$ and keep the
remaining factors fixed. Choose a fixed small $v_0>0$ before any
separation of these supports or any endpoint of \eqref{edge}.
We have $g_*=2h$ on $[0,v_0]$. Choose rational $b_1>0$ so small
that
\begin{equation}\label{smallb}
 b_1<v_0,\qquad M b_1<S_0,\qquad a b_1<v_0-b_1 .
\end{equation}
Take $N_1\ge M$ with $2N_1 b_1>S_0$. In addition to
$y$ in the closed unit disc vary $v(\alpha_i)\ge b_1$ and
$v(h_i)\ge0$, and put
\[
        R_1=(B_{\boldsymbol\alpha}/B_{\boldsymbol\alpha^*})
                    \left(1+\sum_{i=1}^{N_1}h_iY_{b_1}^i\right)^2 .
\]
With $Y_0=1/x$ impose the rows
\begin{align}
 [Y_0^q](R_1-1)&=y\vp_{S_0}[Y_0^q]\wt P_0(Y_0)
                         &&(1\le q\le M,\ q\text{ odd}),\label{strictrows}\\
 [Y_0^{2i}](R_1-1)&=0    &&(1\le i\le N_1).\notag
\end{align}
There are $L+(a+1)/2$ odd rows. Add $p_*$ linear equations
\begin{equation}\label{slice}
 \Lambda_\nu\big((\boldsymbol\alpha-\boldsymbol\alpha^*)/
                   \vp_{b_1}\big)=0\qquad(1\le\nu\le p_*).
\end{equation}
Choose their reductions so the common kernel meets the following
finite union of subspaces only in zero. For any choice of at most
$a$ indices, partition them into at most $p_*$ groups. Take vectors
zero off the indices and constant on each group. Each such space has
dimension $\le p_*$, so the choice is possible over the infinite
field $k$ by finitely many nonempty open conditions. We now have
$l_*+N_1$ equations and the padded solution works at $y=0$.

\begin{lem}\label{boundarylemma}
At every solution of \eqref{strictrows}--\eqref{slice}, all normalized
unknowns other than $y$ lie strictly in their discs, and
\begin{equation}\label{precision}
             v_0^{\rm G}(R_1-1-y\vp_{S_0}\wt P_0)> S_0 ,
\end{equation}
where $v_0^{\rm G}$ is the Gauss valuation in $Y_0$.
\end{lem}
\begin{proof}
The estimate for the tails is the same leading-term argument as
in Lemma~\ref{low}. If a coefficient above degree $M$ has valuation
$\le S_0$, choose the largest degree of minimum valuation among all
nonconstant terms. It is odd and $>M$ by the rows and $2N_1 b_1>S_0$.
Immediately to the right of the source the base change dominates
$2h(r)$, hence gives the new $g$ with slope $>M$. This contradicts
\eqref{budget} with at most $L+a$ new positions. This proves
\eqref{precision}, including strictness for the tails.

All terms of $R_1-1$ thus have valuation at least $S_0$ at the
source. Consequently $g(0)=2h_0$ by the bound and pullback, with
the depth-zero assertion at the root following directly from the
unramified quadratic equation. By \eqref{budget},
$g(b_1)\le2h_0+M b_1$. Let $n_b$ count the listed positions on
$v(x)=b_1$ with multiplicities. On the rest of $[b_1,v_0]$
the slope is at most $2L+a-n_b$. Thus
\[
  2h_0+2L v_0\ \le\ g(v_0)\
  \le 2h_0+M b_1+(2L+a-n_b)(v_0-b_1).
\]
It follows from \eqref{smallb} that $n_b\le a$.

Reduce in $Y_{b_1}$. Through degree $M$, the rows make $R_1$
equal to one on reduction since $Mb_1<S_0$.
The denominator product reduces to one, and the square factor
has only even degrees. Hence the reduced numerator product has
no odd degree through $M$, by multiplying by the inverse of that
square. Its degree is at most $l_*\le M$, so it is a square.
Every nonzero value of $\ol{\alpha_i/\vp_{b_1}}$ occurs an even
number of times. There are at most $p_*$ distinct nonzero values
since $n_b\le a$ and $a$ is odd. Equations \eqref{slice} force
them all to vanish. The even rows then give $\ol h_i=0$ for
every $i$. This proves the strict interior assertion.
\end{proof}

Lemma~\ref{finite} gives a solution at $y=1$. The precision
\eqref{precision} recovers the twist \eqref{strictinput}, up to
base depth $<2h_0$ at a positive source or a base square at the
root. The number of new pairs is at most $L+a$. This proves
Proposition~\ref{replace} in the strict case and completes its
induction.

\section{Conclusion and checks}\label{end}
\begin{proof}[Proposed proof of Proposition~\ref{step}]
Take the reference of Section~\ref{boundary} and apply
Proposition~\ref{replace} at the root. We retain the marked
vertical extension. The rotation branch count is at most
\[
             U+1+2(L+a)=2U+b+2a+1 .
\]
The proper cyclic quotients are already smooth, so \eqref{count}
forces equality and gives a smooth normalization over $R[[T]]$.
The group action extends by normality. The central quotient is
the specified lower normalization since the fraction field
in \eqref{family} is the given one after taking the central
invariants. The square on the base identifies the marked vertical
torsors compatibly with that quotient. The resulting identification
of special function fields extends uniquely to the normal special
discs. In particular all lower maps, including the prescribed map
to the original base, are retained.
\end{proof}

\begin{proof}[Proposed proof of Theorem~\ref{main}]
Use the classification of normal quotients in Section~\ref{intro}.
If needed start with Proposition~\ref{klein} and then apply
Proposition~\ref{step} successively. At each stage take the
marking of the full preceding stage. The quotient isomorphisms
compose. At a split the induction parameters strictly decrease,
with at most one transition to the single-sheet case at fixed size.
All selected rigid points and polynomial solutions are defined
over finite extensions. The auxiliary residue field in the
symbol calculation was used only to test an identity.
Thus the resulting extension of the original coefficient ring is
finite.
\end{proof}

\subsection{Two marked lower lifts with early separation}\label{examples}
Here are two tests of the construction for $D_4$ over a prescribed
$D_2$-cover. All radii in the examples are measured on the original
base. Take $v(A_0)=r_0$ with $0<r_0<1/3$. In each example the
minimal next rotation jump is $7$ and the total number of new pairs
is three. The examples have different distributions of the old
and fixed points.

\begin{ex}[Four fixed points and no old pair]\label{exfixed}
Take the quadratic quotient by rotations with radicand
\[
                 D_5=X^4(X-A_0)^2+4X .
\]
Division by $X^4(X-A_0)^2$ on the boundary gives the special
input $x^{-5}$. The degree bound and \eqref{count} imply good
reduction. The point zero and the three roots of
$X^3(X-A_0)^2=-4$ of valuation $(2-2r_0)/3$ form a cluster.
Their nonzero leading coefficients are distinct by the residual
cubic. The remaining two roots are in $v(X-A_0)>r_0$ by the
Newton polygon. Take one of them, $a_0$, and let
$B_0=a_0-2\sqrt{-a_0}$. The radicand $(X-B_0)^2+4X$ gives the
second quadratic with jump one, sharing $a_0$. There is exactly
one common point by \eqref{count} for the product. Its other
root is at distance of valuation two from $a_0$. The resulting
biquadratic lift is smooth by the three counts.

Here $b=5$, $U=1$. At $r_0$ the two occupied directions have
$(m,j)=(0,2)$ and $(1,1)$. Choose the first direction in
\eqref{split}. In this direction, until the first stop,
\[
                   d=r_0-r/2,\qquad e=r_0+3r/2,\qquad h=2r_0+r .
\]
Thus for $r_0=1/5$ we reach $d=0$ at $r=2/5$ with $e=4/5$
before the four fixed points separate. For $r_0=1/4$ we reach
$d=0$, $e=1$ and separation all at $r=1/2$. For $r_0=3/10$
we reach $h=1$ first, with $d>0$. In each case the first
direction uses one pair. The other direction uses the strict
step $a=1$ with two pairs.

For $j=2$ one can eliminate the residual norm equations by hand.
Set $H=w+t$, $L_1=\ell$ and $CF=c_0w^2+Aw+B$. Then
\eqref{resnorm} gives
\[
       t_0=c_0t+A,\qquad \ell=c_0t^2+At+B+\epsilon C^2,\qquad
                         \ell^2+\epsilon C^2t=0 .
\]
For instance the test coefficients $F=w^2$ and $C=c_0=1$ give
$t^4=0$ for $\epsilon=0$ and $t^4+t+1=0$ for $\epsilon=1$.
The special solution in the first case is isolated even though
its Jacobian is singular.
\end{ex}

\begin{ex}[Two old pairs and a translation vertex]\label{exfree}
Take the quotient by rotations with radicand $D_1=X^2+4X$
and second quadratic with radicand $D_3=X^2(X-A_0)^2+4X$.
The special inputs are $x^{-1},x^{-3}$. The common point is zero,
and \eqref{count} again gives a smooth biquadratic lift.
Besides zero, $D_3$ has a root of valuation $2-2r_0$ and two
roots with $v(X-A_0)>r_0$. The latter two have mutual distance of
valuation $2-2r_0$ by Lemma~\ref{distance}. Now $b=1$, $U=5$.
In the direction of $A_0$ at $r_0$ there are two old pairs and
no fixed point. We have
\[
               d=r_0+3r/2,\qquad e=r_0-r/2,\qquad h=2r_0+r .
\]
For $r_0=1/5$ the translation occurs at $2/5$ with $d=4/5$.
There is still only one occupied base direction here. On either
sheet the critical depth is attained at $3/5$, before the two old
images separate. For $r_0=1/4$ translation and critical depth
coincide. For $r_0=3/10$ the critical vertex precedes translation.
This is the reason to treat the single-sheet case first at a
fixed induction size.
\end{ex}

\subsection{Scope of the checks}
The companion script \texttt{check\_refined\_dihedral\_two.py} uses
exact arithmetic. It solves the critical equations over a finite
field by binary linear algebra, tests the norm factorization in
both cases of $\epsilon$, and checks the two examples' slope
counts. As a further check on \eqref{ric}, the difference of two
solutions divided by $E$ satisfies $J'+J^2=0$ and is $O(w^{-2})$
at infinity. Hence all solutions from one are obtained by adding
$E$ times sums of $1/(w-w_i)$ over even subsets of the distinct
roots of $E$. This also accounts for multiple roots of $E$.
The script tests this description. The cases are finite and do
not verify the ramification or rigid analytic arguments. The
main points for an independent proof audit are the transfer in
Lemma~\ref{core}, the restriction of support in Lemma~\ref{project}
and Section~\ref{parity}, and the use of the given lower disc in
Lemma~\ref{inf}.

For the critical equation the test covers all multisets of two
through nine roots in $\FF_4$ and $c\in\FF_4^\times$, solving
over $\FF_{16}$. For the reduced norm it tests $2\le j\le5$ by
forming factors over $\FF_{4096}$ and substituting the resulting
$H,L_1$ into \eqref{resnorm}. The last tests bound the weighted
supports in Appendix~\ref{direct}, allowing the extra linear
coefficient of the prescribed lift.

\clearpage
\appendix
\section{A direct calculation over an arbitrary small lower lift}
\label{direct}
Here is an independent test of the refined assertion. This appendix
uses the jump calculation, the different criterion, and the
factorization at the vertical place in Section~\ref{paths}. It does
not use the positive-radius conductor arguments or the induction
in residue directions. The final square calculation is adapted from
the ordinary dihedral note. The new issue is to put the
\emph{given} lower action into the range of that calculation.

\begin{prop}\label{smalldirect}
Suppose $b=u_1=1$, so that all three quadratic characters in
the biquadratic quotient have jump one.
\begin{enumerate}
\item Every prescribed marked biquadratic lift extends to every
specified next $D_4$-cover, with no condition on $u_2$.
\item If $u_2=3$ or $5$, every prescribed marked $D_4$-lift
extends to every specified next $D_8$-cover, with no condition on $u_3$.
\end{enumerate}
\end{prop}

\subsection{The given biquadratic lift}
The three quadratic generic branch sets each have two points, and
the third is the symmetric difference of the first two. Move their
common point for the first two to $X=0$. By Lemma~\ref{distance}
the other two points are $-4\alpha,-4\beta$ with
$\alpha,\beta,\alpha-\beta$ units. By the vertical factorization
\eqref{polar}, the actual equations, after changing Kummer generators,
are
\[
             T_0^2=1+4\alpha/X,\qquad S_0^2=1+4\beta/X .
\]
The first is the quotient by rotations. Put
\[
        W=\alpha/X,\qquad Y=(T_0-1)/2,\qquad W=Y^2+Y .
\]
Thus $\sigma Y=-1-Y$. Choose $a$ with
$-a^2/(1+a)=4\beta/\alpha$, and put $a'=a/(1+a)$.
Then $v(a)=1$ and $\ol{a/2}=\sqrt{\ol{\beta/\alpha}}\ne1$.
Taking the reflection fixing $S_0$, we have
\[
 Z=\frac{\sqrt{1+a}\,S_0}{1+a+aY},\quad
 Z^2=\frac{1-aY}{1+a+aY},\quad \tau Z=1/Z .
\]
One may name this reflection in the group throughout both levels.
All generator choices below describe the action on the given rings.
Write
\begin{equation}\label{weakdata}
 Z'=\sqrt{1+a}\,Z=1+2L,\quad C=-\frac{a(2+a)}{4(1+a)},\qquad
 L^2+L=\frac{CY}{1+a'Y},\qquad
 Y=\frac{L^2+L}{C-a'(L^2+L)} .
\end{equation}
In particular $C$ is a unit. The letters $L,W$ in this appendix
are variables, independent of the count and differential used
in the main argument. The reductions $\ell=\ol L$, $c=\ol C$
give
\begin{equation}\label{additive}
            \ol W=c^{-2}\ell^4+(c^{-2}+c^{-1})\ell^2+c^{-1}\ell .
\end{equation}
The biquadratic action on $\ell$ is translation by the four roots
of this separable additive polynomial. On the vertical field
valuation of an integral convergent series in $L$ is the minimum
of the coefficient valuations since $\ell$ is transcendental
over $k$.

\subsection{A direct proof in order eight}
Choose $\xi,\theta$ satisfying
\[
           2\xi-\xi^2=2,\qquad \theta^2-2\theta=\xi^2 C .
\]
Both have valuation $1/2$. Put
$H_0=1+\xi L+\theta Y$, $B_0=1+b_0W$ and
$b_0=\theta^2+4\lambda_0$, with $\lambda_0$ integral. Then
\begin{equation}\label{Pzero}
 P_0=\frac{Z'B_0-H_0^2}{4}
    =\frac{\xi^2a'}4Y(L^2+L)+\frac{\theta^2}2 LW
             -\frac{\xi\theta}2 LY+\lambda_0 Z'W .
\end{equation}
All coefficients are integral by \eqref{weakdata}. Thus
$(V')^2=Z'B_0$ gives an unramified last equation at the vertical
place by $V'=H_0+2M$. It has the action of \eqref{family},
up to the displayed constants. The cyclic rotation quotient has
order four there since its double is the prescribed nontrivial
quadratic character. The extension has full dihedral residue group.
Its last jump is at least three, and there are at most four
rotation points. Hence the jump is three and the lift is smooth
by \eqref{count}.

To get any specified marked layer of jump three, the central
difference is a base Artin--Schreier class of reduced degree
at most one. Indeed any odd degree $h>1$ would have restriction
break $2h-1>3$. Varying $\lambda_0$ realizes the required
linear coefficient on the base since $B_0$ reduces to one.
For any larger jump, write the remaining twist as $1+4P(W)$
with $P$ of odd degree $h\ge3$ and unit leading coefficient.
Choose $t^2 b_0=-4[W^h]P$, so $v(t)=1/2$, and replace $B_0$ by
\[
                     B_0(1+tW^{(h-1)/2})^2+4P(W).
\]
The highest term cancels. The result has degree $\le h-1$ and
gives precisely the required quadratic change at the vertical
place, since the error in multiplying $4P$ by the first summand
is of valuation $>2$. The branch bound is $2+2(h-1)=2h$ for
jump $2h-1$. This proves part (1) of Proposition~\ref{smalldirect}.

\subsection{Normalizing a prescribed order-eight lift}
For part (2) start afresh with the actual given lift. Write
$U=u_2=2q-1$, $q=2,3$. It has exactly $q-1$ new pairs over the
biquadratic lift. We claim that it admits a generator with
\[
                  (V')^2=Z' B_1(W),\qquad
                  B_1(0)=1,\quad \deg B_1=q-1 ,
\]
where $B_1$ has positive nonconstant valuations and $B_1/B_0$
is an unramified quadratic class on the vertical base field.

Indeed compare it with the preceding construction for $\lambda_0=0$
as marked lifts over the same biquadratic ring. Their central
difference is a quadratic base character unramified at the vertical
place, since both torsors are unramified there. By \eqref{polar}
its unit part is a square. In the product with $B_0$, the odd
orders away from the three biquadratic branch points give exactly
the new pairs of the prescribed cover. The remaining factors away
from $X=0$ are $1+4\alpha/X$ and $1+4\beta/X$ up to squares.
Both are already squares in the biquadratic field, and unramified
classes at the vertical place on the base. The parity at $X=0$
is forced by \eqref{polar}. Absorb these factors into the
generator of the actual field. This proves the claim. In doing
so, the actual rotation on $V'$ is still by a primitive fourth
root, and $(\tau V')V'$ is a constant times $B_1$. Its square is
$(1+a)B_1^2$. The sign is taken from the given action.

For $q=2$ write $B_1=1+bW$. The unramified ratio to
$1+\theta^2W$ forces $v(b-\theta^2)\ge2$, since otherwise its
first perturbation has nonsquare linear reduction. Thus take
$B_1=B_0$ with the corresponding $\lambda_0$ and put
$(H,P)=(H_0,P_0)$.

For $q=3$ write $B_1=1+bW+b_2W^2$. Take $b_0=\theta^2$ and
choose $t$ with $t^2+2b_0t=b_2$. We have $v(t)>0$ and
\[
 B_1-B_0(1+tW)^2=(b-b_0-2t)W-b_0 t^2 W^3 .
\]
Both coefficients have valuation at least two. Otherwise the
first nonzero reduction in this difference has only odd degrees
and the ratio cannot be unramified. The cubic coefficient has
valuation exactly two, since a linear residual twist cannot change
jump three to five. In particular $v(t)=1/2$ and $v(b)=v(b_2)=1$.
Thus for integral $\lambda_1$ and unit $\lambda_3$ we have
\begin{align*}
 B_1&=B_0(1+tW)^2+4(\lambda_1 W+\lambda_3 W^3),\\
 H&=H_0(1+tW),\qquad
 P=P_0(1+tW)^2+Z'(\lambda_1 W+\lambda_3 W^3).
\end{align*}
The linear term is allowed here because the lower lift has been
prescribed. In both cases
\[
                 V'=H+2M,\qquad M^2+HM=P .
\]
These are integral equations at the vertical place with separable
residue over the biquadratic field.

Choose $D=D(Y)$ of degree $q-1$, $D(0)=1$, such that
$D\sigma D$ is a unit constant times $B_1$, by choosing one point of
each pair. Its nonconstant coefficients have positive valuation.
When $q=2$ write $D=1+gY$. Then $g^2=-b_0(1-g)$, so
$v(g)=1/2$ and $v(g+\theta)=3/4$. Indeed in
$(g+\theta)^2$ the term $b_0g$ of valuation $3/2$ is uniquely
lowest. For $q=3$ write
$D=1+d_2 W+\Delta Y$. Comparing coefficients gives
\[
 d_2^2=(1-\Delta)[W^2]B_1,\qquad
 2d_2-d_2\Delta-\Delta^2=(1-\Delta)[W]B_1 .
\]
Thus $v(d_2)=1/2$ and $v(\Delta)\ge1/2$, since otherwise
$\Delta^2$ would be the unique term of lowest valuation.

\subsection{A scalar square approximation}
Up to constants and squares over the degree-four rotation field,
the last radicand in \eqref{family} is
\[
                 V'D\,B_2(W),\qquad B_2=1+pW+bW^q .
\]
Indeed $(V'/D)\tau(V'/D)$ is a unit constant, so rescaling
normalizes the actual reflection. Choose the primitive eigenvalue
for the next generator to square to the actual one on $V'/D$. At the pole of $Y$ the degree
of $D$ cancels the pole order of $V'$.
Here $p,b$ are fresh scalar unknowns. We reduce the square
approximation to the $L$-disc, and use $R$ locally for the function
\[
               R=HD(1-\xi^2P).
\]
In the algebra of $M$ one has
\begin{equation}\label{scalar}
                  V'D\equiv R(1+\xi M)^2\pmod{4}.
\end{equation}
The constant part on the right is $HD(1-\xi^4P^2)$.
The coefficient of $M$ in $(1+\xi M)^2$ is
$2+\xi^2(1-H)$. After multiplication the error in this coefficient
modulo four is $D(H-1)(2-\xi^2 H)$, which vanishes since
$v(H-1)\ge1/2$ and $v(2-\xi^2H)\ge3/2$.

Here and below a degree bound modulo $v\ge r$ means that the
coefficients above the stated degree all have valuation at least $r$.
Write $[j]$ for coefficient extraction in $L$. We list the estimates
needed to select $p,b$ in the following table.
\begin{equation}\label{degree-table}
\begin{array}{c|ccc|ccc}
 &\multicolumn{3}{c|}{\text{degree of }R\text{ modulo }v\ge}
 &\multicolumn{3}{c}{\text{valuations}}\\
 q&1&3/2&2&[9]R &[9](RW)&[9](RW^q)\\
\hline
 2 &2&5&7&\ge2&1&1/2\\
 3 &4&12&16&1&\ge1&0
\end{array}
\end{equation}

To check the table, put $Y_0=(L^2+L)/C$. Modulo four,
$Y\equiv Y_0+a'Y_0^2$ and $W\equiv Y_0^2+Y_0+a'Y_0^2$,
so both have degree at most four and $Y$ has degree two modulo
$v\ge1$. The series $P$ has degree at most five or twelve modulo
$v\ge1$, by \eqref{Pzero} and the formula for $P$. Also
$v(HD-1)\ge1/2$. For $q=2$, expand
\[
 HD=1+\xi L+(\theta+g)Y+\xi gLY+\theta gY^2.
\]
This has degree at most four modulo four. Thus $R$ has the bounds
in the first row. In $[9](RW)$ the term at valuation one is the
degree-five term of $-\xi^2 P_0$ times the degree-four term of
$W$. In $[9](RW^2)$ the term at valuation $1/2$ is contributed
by $\xi L W^2$. For $q=3$, the three factors
$H_0,1+tW,D$ have product of degree at most twelve modulo four
and at most four modulo $v\ge1$. In valuation one its degree
is at most eight, since each nonconstant factor starts at
valuation $1/2$ and has degree at most four modulo four.
Consequently $[9]R$ at valuation one comes from
$-\xi^2\lambda_3 W^3$ alone. The additional term
$-\xi^2\lambda_1 W$ has degree at most four in that grade. The coefficient of $\ell^9$ in
$\ol W^3$ is $c^{-5}$ by \eqref{additive}. This proves the
remaining entries, including the unit in the last column.

\subsection{Five or eight quadrics}
Let $r=5$ for $q=2$ and $r=8$ for $q=3$. Write
$T=1+\sum_{i=1}^r t_i L^i$. First set
\begin{equation}\label{pb}
 p=\frac{2t_1-[1]R}{[1]W},\qquad
 b=\frac{[9]T^2-[9]R-p[9](RW)}{[9](RW^q)} .
\end{equation}
These formulas impose degrees one and nine of $RB_2=T^2$,
using $R(0)=1$. Now impose
\begin{equation}\label{even}
                     [2i](T^2-RB_2)=0,\qquad 1\le i\le r .
\end{equation}
The polynomials $p,b$ in the unknowns have coefficients of valuation
at least $1/2$. Indeed $[1]W$ is a unit, $v([1]R)\ge1/2$, and
the odd coefficient $[9]T^2$ is divisible by two. Apply
\eqref{degree-table}. Thus the equations reduce to $t_i^2=0$.
The projective argument in Lemma~\ref{matrices} gives an integral
solution. In fact $v(t_i)\ge1/4$ since all terms besides the
diagonal squares have valuation at least $1/2$ at that solution.
In the case $q=3$ we already deduce $v(b)=1$, because $[9]R$
is the only term of valuation one in the numerator.

For $q=2$, the improved bound on $t_i$ gives
$v([9]T^2)\ge3/2$, hence $v(b)\ge1$. Modulo $v\ge1$, $RB_2$
then has degree at most four, because $R-1$ and $p$ have valuation
at least $1/2$. Thus $v(t_i)\ge1/2$ for $i\ge3$, giving
$v([9]T^2)=v(2t_4t_5)\ge2$. Moreover $v([1]R)=1/2$ by the
expansion of $HD$ and $v(g+\theta)>1/2$. Hence $v(p)=1/2$.
The numerator for $b$ has valuation exactly $3/2$, and $v(b)=1$.

It follows that $B_2$ in the variable $\vp_{1/q}W$ reduces to a
squarefree polynomial of degree $q$. For $q=2$ its linear term
is nonzero. For $q=3$ it is one plus a nonzero cubic monomial.
Also $RB_2$ has degree at most $2r$ modulo four.
Indeed the degrees of $R,pRW,bRW^q$ are bounded respectively
by $7,9,10$ for $q=2$ and $16,16,16$ for $q=3$, by
\eqref{degree-table}.

\subsection{The remaining odd coefficients}
We claim $RB_2\equiv T^2\bmod 4$. Suppose that the minimum
valuation $e'$ of the error is $<2$. It is positive. Divide the
error by $\vp_{e'}$ and reduce, obtaining a nonzero polynomial
$E(\ell)$ of degree at most $2r$. All its degrees are odd by
\eqref{even}, and the coefficients of degrees one and nine are
zero by \eqref{pb}. In particular $E'(\ell)\ne0$.

The square class of $V'DB_2$ over the preceding field is invariant
under the full $D_4$ by the dihedral construction \eqref{family},
since the last kernel is central. By \eqref{scalar}, after dividing
by $T^2(1+\xi M)^2$ its first nonconstant term at valuation $e'$
has residue $E(\ell)$. Thus $E'(\ell)\dd\ell$ is invariant under
the four translations of \eqref{additive}. To justify this
directly, for any deck transformation the quotient of the
transformed unit by the unit is a square. If its first difference
is at valuation $e'<2$, the leading residue of the difference
is a square. Indeed for a square root $1+u$ one has
$v(2u+u^2)=2v(u)$ in this range. Hence the differential of the
transformed $E$ minus $E$ vanishes in the residue field of the
$M$-extension. The extension of $k(\ell)$ is separable, so this
equality holds already in $k(\ell)$.

The invariants in $k[\ell]$ are $k[\ol W]$, by the separable
degree-four quotient. Because $E'$ itself has derivative zero and
$\ol W'$ is a unit, $E'\in k[\ol W^2]$. Its degree is at most
$2r-2\le14$, so $E'=a_0+a_1\ol W^2$. The coefficients in degrees
zero and eight vanish, forcing $a_0=a_1=0$. This contradiction
proves the claim.

\begin{proof}[Completion of Proposition~\ref{smalldirect}(2)]
The square approximation just proved gives the unramified
last equation at the vertical place. The cyclic rotation part
there has full order since its double has order four. The group
is the marked dihedral group by \eqref{family}. The $2q$ old
points and at most $2q$ new points force the minimal jump $4q-1$
by Proposition~\ref{jumps} and \eqref{count}.

For a prescribed minimal layer the central difference is a base
Artin--Schreier polynomial of odd degree at most $2q-1$, or zero.
Take its integral lift $P_2$ in $W$, with zero constant term,
and put $F_2=1+4P_2$. It reduces to one in $w'=\vp_{1/q}W$.
Kill degrees $q+1,\ldots,2q$ of
\[
                B_2 F_2\Big(1+\sum_{i=1}^q a_i(w')^i\Big)^2
\]
in $w'$ by Lemma~\ref{matrices} with $m=q-1$.
All $a_i$ reduce to zero by the same invertibility. Truncate to
degree $q$. The scaled reduction remains squarefree of degree $q$.
All omitted terms have valuation $>2$ in $W$, so the base twisting
class has been matched, including the marking. This proves the
minimal case. For any larger jump apply Lemma~\ref{poly} below
to restore the higher terms of the central input. Its degree
$h=2q+e$ gives jump $2h-1$, and the count is at most
$2q+2(q+e)=2h$. This gives the last assertion by \eqref{count}.
\end{proof}

\subsection{Polynomial lemmas for the explicit calculation}
\begin{lem}[Two coefficient matrices]\label{matrices}
Suppose $Q\in k[w]$ is squarefree of degree $q$ with $Q(0)=1$.
For $m=q-1$ or $m=q$ the map
\[
 T\longmapsto\big([w^j](QT^2)\big)_{m\le j<m+q},\qquad \deg T<q,
\]
is invertible as a linear map in the squared coefficients of $T$.
Consequently a system of $q$ integral equations of degree at most
two in $q$ variables whose homogeneous quadratic parts reduce to
this map has an integral solution after a finite extension.
\end{lem}
\begin{proof}
If $QT^2=R+O(w^{m+q})$ with $\deg R<m$, then
$QR'-Q'R$ is divisible by $w^{m+q-1}$ and has degree at most
$m+q-2$. Squarefreeness implies $Q\mid R$, so $R=0$ and $T=0$.
This includes $m=0$, when $R$ is zero from the start.
The homogeneous quadrics have no common projective zero on the
special fibre, hence none on the geometric generic fibre by
properness. Homogenizing the equations in $\PP^q$ gives a
nonempty intersection by the projective dimension theorem, all
of it affine. Any solution is integral since otherwise rescaling
and reducing would give a common zero of the reduced quadrics at
infinity. A closed point suffices.
\end{proof}

\begin{lem}\label{poly}
Let $q\ge1$, $p_0=\vp_{1/q}$, and $B_*(W)=Q_*(p_0W)$ where
$Q_*(0)=1$, $Q_*$ is integral of degree $q$ and $\ol Q_*$ is
squarefree of degree $q$. Given odd $e\ge1$, put $h=2q+e$.
For an integral polynomial $P_1(W)$ of degree $h$, with zero
constant term and unit leading coefficient, there is a polynomial
$B$ of degree at most $q+e$, constant term one, such that on the
closed $W$-disc
\begin{equation}\label{twist}
       \frac{B}{B_*(1+4P_1(W))}
       \quad\text{is the square of an analytic unit}.
\end{equation}
The nonconstant coefficients have positive valuation.
\end{lem}
\begin{proof}
Use $w=p_0 W$, $a=(e+1)/2$, $\nu=\vp_{-e/(2q)}$, and
\[
     H=1+\nu w^a\sum_{i=0}^{q-1}t_i w^i,\qquad
     P=Q_*(w)H^2+4P_1(w/p_0) .
\]
Solve for integral $t_i$ by setting $[w^j]P=0$ for
$q+e+1\le j\le h$. After division by $\nu^2$, the $q$ equations
are integral. Indeed each coefficient of $4P_1(w/p_0)$ has valuation
at least $2-h/q=-e/q=v(\nu^2)$, with equality only in the last
degree. The reduction of the quadratic part is the map
\[
  T\longmapsto \big([w^j](\ol Q_* T^2)\big)_{q\le j\le2q-1},
             \qquad T=\sum_{i=0}^{q-1}\ol t_i w^i .
\]
Indeed the shift in degree from the square is $2a=e+1$.
Lemma~\ref{matrices} with $m=q$ gives an integral solution.

Take $B$ to be the truncation of $P$ through degree $q+e$, written
in $W$. In degrees $>h$ the part $Q_*H^2$ has coefficients in $w$
of valuation at least $-e/q$, hence in $W$ of valuation $>2$.
In $W$ all nonconstant terms of $H$ have valuation at least
$a/q-e/(2q)=1/(2q)$. Hence
\[
 B\equiv P\equiv B_*H^2(1+4P_1(W))\pmod{v>2}
\]
on the unit disc. In the second congruence we used that
$B_*H^2-1$ has strictly positive valuation there. This proves
\eqref{twist}.
\end{proof}

\end{document}